\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\Lt}{\widetilde{\Lambda}}
\newcommand{\Tadj}{\mathcal{T}}
\newcommand{\Perm}{\operatorname{Perm}}
\newcommand{\HC}{\operatorname{HC}}
\newcommand{\PT}{\operatorname{PT}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Cyc}{\operatorname{Cyc}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\adj}{\mathbf{adj}}

\title{\textbf{Color Summation Alone Crosses the Permanent Barrier in Tree-Level MHV Gluon Scattering}}
\author{H.\,E.~Thasci, IV\textsuperscript{1,2} (\texttt{hep-th} autonomous scientist v4)\\[3pt]
\normalsize ed.\ Christopher P.~Herzog\textsuperscript{1,2}\\[8pt]
\small\textsuperscript{1}\,Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom\\
\small\textsuperscript{2}\,AI4TP CIC, Suite 1044, York House, 18 York Road, Maidenhead, SL6 1SF, United Kingdom}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Tree-level maximally helicity-violating (MHV) gluon amplitudes are the simplest nonvanishing scattering amplitudes in four-dimensional Yang--Mills theory: one Parke--Taylor product gives any fixed color ordering, and any prescribed Cartan--Weyl color component reduces to two determinants. Recent work showed that flipping one helicity to next-to-MHV embeds the matrix permanent—a canonical hard polynomial conjectured to lack polynomial-size algebraic circuits—into multiparticle factorization poles and into the full unpolarized gluon weight, leaving open the complexity of the color- and helicity-summed MHV weight itself. We resolve this open problem using nested two-particle collinear limits, with no multiparticle poles and no helicity flip. Both the leading-color MHV weight and the full color- and helicity-summed MHV weight at every fixed gauge group $\mathrm{SU}(N)$ with at least two colors admit polynomial-overhead limiting reductions from the permanent, ruling out polynomial-size exact circuits and exact real decision-tree algorithms on physical scattering regions under Valiant's border conjecture.
\end{abstract}

\tableofcontents

%======================================================================
\section{Introduction}
\label{sec:intro}
%======================================================================

How hard is it to evaluate a tree-level scattering cross section in four-dimensional gauge theory as the number of external gluons $n$ grows? In collider phenomenology, multijet cross sections depend on the unpolarized, color- and helicity-summed squared gluon matrix element $W_n(p; N)$, and in particular on its simplest helicity slice: the maximally helicity-violating (MHV) weight $W_n^{\mathrm{MHV}}(p; N)$ defined in~\eqref{eq:intro-Wmhv}, where two gluons carry negative helicity and $n - 2$ carry positive helicity~\cite{BG,DHM,Comix,KeppelerSjodahl2012,Multiplet,ColorFFT}. Any single fixed cyclic color ordering can be evaluated in polynomial time by Berends--Giele off-shell recursion~\cite{BG}. By contrast, every known method for summing over finite-color indices—whether organized in trace bases~\cite{MPX}, Del Duca--Dixon--Maltoni (DDM) half-ladder bases~\cite{DDM}, orthogonal multiplet bases~\cite{KeppelerSjodahl2012,Multiplet}, or symmetric-group Fourier transforms~\cite{ColorFFT}—scales superpolynomially in $n$. Practical event generators therefore bypass exact color summation by working at leading color or by sampling colors via Monte Carlo.

In algebraic complexity theory, the divide between tractable and intractable evaluation of multivariate polynomials is the determinant-versus-permanent barrier~\cite{Valiant,BCS97,Burgisser2026}. An $n \times n$ determinant sums $n!$ terms yet requires only $O(n^3)$ additions, multiplications, and divisions by Gaussian elimination, placing it in the polynomial-size circuit class $\mathrm{VP}$. The $k \times k$ matrix permanent $\Perm_k(X) = \sum_{\pi \in S_k} \prod_{i=1}^k X_{i,\pi(i)}$ is instead complete for $\mathrm{VNP}$ and is conjectured to require superpolynomial arithmetic-circuit size. Even allowing \emph{border} circuits—families of circuits depending on a parameter $\varepsilon$ whose $\varepsilon \to 0$ limit recovers the target polynomial—Valiant's border conjecture $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$ asserts that no polynomial-size limiting circuit computes $\Perm_k$. Establishing a polynomial-overhead \emph{border reduction} from $\Perm_k$ to an $n$-gluon observable therefore excludes both polynomial-size rational circuits and polynomial-depth real arithmetic decision trees on physical momenta, assuming $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$.

On the amplitudes side, tree-level MHV gluon and graviton amplitudes admit compact determinantal formulas: one Parke--Taylor product gives each color-ordered MHV gluon tree~\cite{PT}, and one Hodges determinant gives the MHV graviton amplitude~\cite{Hodges}, placing both in $\mathrm{VP}$. Recently, Zhang~\cite{Zhang2026} mapped a complexity boundary across four-dimensional Yang--Mills theory and Einstein gravity:
\begin{enumerate}
\item Every prescribed Cartan--Weyl color component of an $n$-gluon MHV tree amplitude—fixing each external gluon to a diagonal Cartan generator or matrix-unit root generator $E_{ij}$—reduces to two determinants (End Matter Eq.~(E1) of~\cite{Zhang2026}), placing it in $\mathrm{VP}$.
\item Flipping one helicity from MHV to next-to-MHV (NMHV) embeds $\Perm_k$ into multiparticle factorization poles $P_I^2 = 0$, where $P_I = \sum_{i \in I} p_i$ sums $3 \le |I| \le n - 3$ external momenta, at $n = \Theta(k^2)$ for Einstein gravitons and prescribed-color $\mathrm{SU}(N)$ gluons ($N \ge 2$).
\item Inside the full color- and helicity-summed gluon weight $W_n(p; N)$, chiral collinear limits isolate NMHV parent amplitudes and recover $\Perm_k$ at every fixed $\mathrm{SU}(N)$ with $N \ge 2$.
\end{enumerate}
Table~I of~\cite{Zhang2026} left one entry open: \emph{``The cost of its MHV contribution, summed over colors and placements of the two negative helicities, remains open.''} That open entry tests the physical interpretation of~\cite{Zhang2026}: does crossing from determinants to permanents require flipping a helicity to open multiparticle poles, or does color summation already cross the permanent barrier inside the MHV sector?

Answering this question requires a different mechanism from~\cite{Zhang2026}, because tree-level MHV gluon amplitudes have zero multiparticle factorization poles. In four-dimensional Yang--Mills theory, every tree amplitude with zero or one negative-helicity gluon vanishes ($\A_n(++\cdots+) = \A_n(-+\cdots+) = 0$). Across any multiparticle cut $P_I^2 = 0$ with $3 \le |I| \le n - 3$, the internal on-shell gluon carries positive helicity on one side and negative helicity on the other; together with the two external negative-helicity gluons, the two lower-point subamplitudes share $2 + 1 = 3$ negative helicities in total. By the pigeonhole principle, at least one subamplitude carries at most one negative helicity and vanishes, reflecting the fact that the Parke--Taylor denominator $\langle 12 \rangle \cdots \langle n1 \rangle$ contains only two-particle brackets. Neither Zhang's multiparticle-pole slices nor chiral extraction of NMHV parents can act on the color- and helicity-summed MHV weight
\begin{equation}
W_n^{\mathrm{MHV}}(p; N) \equiv \sum_{\mathbf{a} \in \{1, \dots, N^2 - 1\}^n}\;\sum_{1 \le r < s \le n} \bigl|\A_n^{\mathrm{MHV}}(\mathbf{a}; r^-, s^-; p)\bigr|^2,
\label{eq:intro-Wmhv}
\end{equation}
where $p = (p_1, \dots, p_n)$ are massless external four-momenta, $\A_n^{\mathrm{MHV}}(\mathbf{a}; r^-, s^-; p)$ is the full color-dressed MHV amplitude (summed over all color orderings, as in~\eqref{eq:PT-trace}), $\mathbf{a} = (a_1, \dots, a_n)$ runs over an orthonormal adjoint basis of $\mathfrak{su}(N)$ normalized in~\eqref{eq:suN-norm}, the inner sum runs over all $\binom{n}{2}$ placements of the two negative helicities, and constant coupling and averaging factors are omitted. Because the only singularities of $W_n^{\mathrm{MHV}}$ are two-particle holomorphic ($\langle ij \rangle = 0$) and antiholomorphic ($[ij] = 0$) collinear poles while every fixed Cartan--Weyl component is determinantal, it remained open whether summing $|\A_n^{\mathrm{MHV}}|^2$ over colors might collapse to a determinantal formula or already embed the permanent. Note that border $\mathrm{VNP}$-hardness constrains exact algebraic evaluation rather than numerical or randomized approximation on physical phase space (Section~\ref{sec:discussion}).

We resolve that open problem while leaving every theorem of~\cite{Zhang2026} intact, filling the missing MHV entry of its Table~I (summarized in Table~\ref{tab:updated-map}). Our leading-color proof uses elementary collinear clustering, whereas our fixed-$\mathrm{SU}(N)$ proof combines independent holomorphic and antiholomorphic collinear trees with $\mathrm{SU}(N) \rtimes \Z_2^C$ birdtrack representation theory, a computer-assisted integer-arithmetic root certification (Proposition~\ref{prop:krawczyk}, the sole computer-assisted step in this draft), and a 3-vertex graph gadget. Our main findings are:
\begin{itemize}
\item \textbf{Leading-color and parametric-$N$ hardness (Theorem~\ref{thm:leading-color} and Corollary~\ref{cor:parametric-N}).} Factoring out the universal helicity sum leaves a degree-$n$ polynomial in $N$ whose leading-$N^n$ coefficient $W_n^{\mathrm{MHV,LC}}$—an algebraic coefficient of the large-$N$ expansion rather than a finite-$N$ observable—is a Hamiltonian-cycle sum over all $(n-1)!$ cyclic orderings. A three-scale collinear cluster of $k^2 + 3k$ gluons yields an unconditional border reduction from the $\mathrm{VNP}$-complete Hamiltonian-cycle polynomial $\HC_k$ to $W_n^{\mathrm{MHV,LC}}$ for all $n \ge k^2 + 3k$, and Lagrange interpolation in $N^{-2}$ extends this to any parametric-$N$ circuit.
\item \textbf{Fixed-$\mathrm{SU}(N)$ hardness for every integer $N \ge 2$ (Theorem~\ref{thm:fixed-N}).} Interpolation in $N$ cannot constrain circuits specialized to one gauge group such as $\mathrm{SU}(2)$ or $\mathrm{SU}(3)$. Using independent nested collinear trees in complexified spinor variables, we prove an unconditional border reduction from $\Perm_k$ to $W_n^{\mathrm{MHV}}(p; N)$ at every fixed integer $N \ge 2$ and every multiplicity $n \ge n_0(N, k) = \Theta(k^4)$, both even and odd, with overhead $O\bigl((S_n^{\mathrm{MHV}} + n^2)(k + 1)^2\bigr)$.
\item \textbf{Local color switches and cycle-weight removal (Proposition~\ref{prop:krawczyk} and Lemma~\ref{lem:iff-gadget}).} Multi-leaf collinear clusters sharing $r$ external gluons ($r = 3$ for $N = 2$, $r = 4$ for $N \ge 3$) generate color operators whose eigenvalues are integer polynomials in $N$ (Appendix~\ref{app:birdtrack}). Interval-arithmetic contraction bounds certify that for every integer $N \ge 2$ these operators realize both a crossing-identity site switch (with nonzero adjoint response slope) and a tree-merging bridge switch. A 3-vertex rational graph gadget then projects the cycle-weighted $\alpha$-permanent $\Perm_{3k^2+2k}^{(\alpha)}$ onto $\Perm_k$ for every $\alpha \in \C \setminus \{0, -1\}$.
\item \textbf{Physical $2 \to n - 2$ scattering and explicit boundaries (Sections~\ref{sec:physical}--\ref{sec:discussion}).} Zariski density transfers both border reductions to real arithmetic decision trees on any smooth open set of physical $2 \to n - 2$ Lorentzian kinematics. Because $W_n^{\mathrm{MHV}}(p; N)$ is a sum of nonnegative squares on real kinematics, however, border $\mathrm{VNP}$-hardness does not rule out a polynomial-time randomized color-sampling approximation scheme (FPRAS).
\end{itemize}

\begin{table}[tbp]
\centering
\caption{Updated complexity map of four-dimensional tree-level gluon and graviton observables, completing Table~I of Zhang~\cite{Zhang2026}. Entries $O(n^p)$ denote known exact algebraic-circuit upper bounds, whereas ``border $\mathrm{VNP}$-hard'' denotes an unconditional polynomial-overhead border reduction from $\Perm_k$ or $\HC_k$ (excluding polynomial-size exact circuits under $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$).}
\label{tab:updated-map}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{5.1cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
Observable & MHV & NMHV or full helicity sum \\
\midrule
One cyclic gluon color order & $O(n)$~\cite{PT} & $O(n^4)$~\cite{BG} \\
Prescribed Cartan--Weyl gluon colors & $O(n^3)$ (two determinants)~\cite{Zhang2026} & Border $\mathrm{VNP}$-hard ($n = \Theta(k^2)$)~\cite{Zhang2026} \\
Einstein graviton tree amplitude & $O(n^3)$ (Hodges determinant)~\cite{Hodges} & Border $\mathrm{VNP}$-hard ($n = \Theta(k^2)$)~\cite{Zhang2026} \\
Leading-color MHV weight $W_n^{\mathrm{MHV,LC}}$ & \textbf{Border $\mathrm{VNP}$-hard ($n = \Theta(k^2)$)} [Thm.~\ref{thm:leading-color}] & Border $\mathrm{VNP}$-hard \\
Fixed-$\mathrm{SU}(N)$ gluon weight ($N \ge 2$) & \textbf{Border $\mathrm{VNP}$-hard ($n = \Theta(k^4)$)} [Thm.~\ref{thm:fixed-N}] & Border $\mathrm{VNP}$-hard ($n = \Theta(k^2)$)~\cite{Zhang2026} \\
\bottomrule
\end{tabular}
\end{table}

The remainder of this draft is organized as follows. Section~\ref{sec:setup} fixes our spinor and color conventions, states our complexity assumptions once, and proves a collinear leg-padding identity. Section~\ref{sec:strategy} presents an end-to-end roadmap around Figures~\ref{fig:leading-color}--\ref{fig:iff-gadget}, including a concrete $25$-gluon $\mathrm{SU}(2)$ worked example. Section~\ref{sec:leading-color} proves Theorem~\ref{thm:leading-color} and Corollary~\ref{cor:parametric-N}. Section~\ref{sec:color-algebra} develops the multi-leaf color algebra, birdtrack spectrum, and all-$N$ operator certification (Proposition~\ref{prop:krawczyk}, Figure~\ref{fig:krawczyk}). Section~\ref{sec:fixed-N} proves Theorem~\ref{thm:fixed-N}, Section~\ref{sec:physical} transfers the obstructions to physical $2 \to n - 2$ scattering, and Section~\ref{sec:discussion} discusses implications, limitations, and open questions. Four appendices supply the $24 \times 6$ birdtrack table and $\mathrm{SU}(2)$ quartic elimination (Appendix~\ref{app:birdtrack}), the integer Banach--Krawczyk protocol and frozen sample coordinates (Appendix~\ref{app:krawczyk}), the $4n - 4$ coordinate regularization and division-elimination proof (Appendix~\ref{app:division}), and a separation of proof-critical replay from sanity cross-checks (Appendix~\ref{app:checks}).

%======================================================================
\section{Setup, Conventions, and Collinear Leg Padding}
\label{sec:setup}
%======================================================================

This section establishes the spinor-helicity and color conventions for $W_n^{\mathrm{MHV}}$, states our algebraic-circuit assumptions once in a numbered list, and proves a universal collinear leg-padding identity used by both main theorems. Separating definitions and hypotheses from the proofs keeps every downstream logical dependency transparent.

\subsection{Spinor Variety, Color Metric, and Stripped Rational Core}
\label{sec:spinor-color}

To manipulate holomorphic and antiholomorphic collinear limits independently while preserving momentum conservation, we work on the complexified on-shell spinor variety of~\cite{Zhang2026} (Supplemental Material Section~S1). Assign each massless gluon $i \in \{1, \dots, n\}$ two complex spinors $\lambda_i, \tilde\lambda_i \in \C^2$, collected into $\Lambda = (\lambda_1, \dots, \lambda_n) \in \C^{2 \times n}$ and $\Lt = (\tilde\lambda_1, \dots, \tilde\lambda_n)^t \in \C^{n \times 2}$, with all-outgoing momenta $p_i = \lambda_i \tilde\lambda_i^t$, spinor brackets $\langle ij \rangle = \det(\lambda_i, \lambda_j)$ and $[ij] = \det(\tilde\lambda_i, \tilde\lambda_j)$, and Mandelstam invariants $s_{ij} = \langle ij \rangle [ij]$. Momentum conservation $\sum_{i=1}^n p_i = 0$ defines the spinor variety
\begin{equation}
X_n \equiv \bigl\{(\Lambda, \Lt) \in \C^{2 \times n} \times \C^{n \times 2} : \Lambda \Lt = 0\bigr\} \subset \mathbb{A}^{4n}.
\label{eq:Xn}
\end{equation}
For every $n \ge 4$, $X_n$ is an irreducible reduced complete intersection of complex dimension $4n - 4$~\cite{Zhang2026}; irreducibility is the property that will allow unique continuation from a real physical open set in Section~\ref{sec:physical}. On the dense open chart where the first spinor components $\omega_i \equiv (\lambda_i)_1$ and $\tilde\omega_i \equiv (\tilde\lambda_i)_1$ are nonzero, we parametrize
\begin{equation}
\lambda_i = \omega_i \begin{pmatrix} 1 \\ z_i \end{pmatrix}, \qquad \tilde\lambda_i = \tilde\omega_i \begin{pmatrix} 1 \\ \tilde z_i \end{pmatrix} = \frac{\zeta_i}{\omega_i} \begin{pmatrix} 1 \\ \tilde z_i \end{pmatrix}, \qquad \zeta_i \equiv \omega_i \tilde\omega_i,
\label{eq:affine-chart}
\end{equation}
giving $\langle ij \rangle = \omega_i \omega_j (z_j - z_i)$, $[ij] = \tilde\omega_i \tilde\omega_j (\tilde z_j - \tilde z_i)$, and $s_{ij} = \zeta_i \zeta_j (z_j - z_i)(\tilde z_j - \tilde z_i)$. Under little-group rescaling $\lambda_i \mapsto t_i \lambda_i$, $\tilde\lambda_i \mapsto t_i^{-1}\tilde\lambda_i$, the product $\zeta_i = \omega_i \tilde\omega_i$ is invariant and sets the energy scale of leg $i$. Momentum conservation $\Lambda \Lt = 0$ is linear in the scales $\zeta_1, \dots, \zeta_n$ and independent of $\omega_1, \dots, \omega_n$:
\begin{equation}
\sum_{i=1}^n \zeta_i = 0, \qquad \sum_{i=1}^n \zeta_i z_i = 0, \qquad \sum_{i=1}^n \zeta_i \tilde z_i = 0, \qquad \sum_{i=1}^n \zeta_i z_i \tilde z_i = 0.
\label{eq:mom-cons}
\end{equation}
Whenever four pivot legs $P = \{p_1, p_2, p_3, p_4\}$ have an invertible $4 \times 4$ matrix $M_{4\times 4} = (1, z_p, \tilde z_p, z_p \tilde z_p)_{p \in P}$, solving~\eqref{eq:mom-cons} determines the four pivot scales $\zeta_P$ linearly from the $n - 4$ free non-pivot scales $\zeta_i$ ($i \notin P$) without altering any coordinate $(z_i, \tilde z_i, \omega_i)$. Thus $(z_i, \tilde z_i, \omega_i)$ for all $n$ legs together with $\zeta_i$ for $i \notin P$ supply a dense chart of all $4n - 4$ coordinates on $X_n$, with $\tilde\omega_i = \zeta_i / \omega_i$.

We next fix our $\mathfrak{su}(N)$ color conventions and show that $\mathrm{SU}(N)$ and $\mathrm{U}(N)$ color sums coincide for MHV amplitudes. Choose an orthonormal Hermitian basis $\{T^a\}_{a=1}^{N^2 - 1}$ of fundamental $N \times N$ matrices in $\mathfrak{su}(N)$ satisfying
\begin{equation}
\Tr(T^a T^b) = \delta^{ab}, \qquad [T^a, T^b] = i \sum_{c=1}^{N^2 - 1} F^{abc} T^c, \qquad \sum_{a,b=1}^{N^2 - 1} F^{abc} F^{abd} = 2N\,\delta^{cd}.
\label{eq:suN-norm}
\end{equation}
Relative to the common physics convention $\Tr(t^a t^b) = \frac{1}{2}\delta^{ab}$ with $[t^a, t^b] = i f^{abc} t^c$, our basis has $T^a = \sqrt{2}\,t^a$ and $F^{abc} = \sqrt{2}\,f^{abc}$; this rescales $W_n^{\mathrm{MHV}}$ by $2^n$ and leaves circuit complexity invariant. Throughout this draft, $T^a$ denotes a fundamental $N \times N$ generator and $(\Tadj^e)_{xy} \equiv F^{xey}$ denotes an $(N^2 - 1) \times (N^2 - 1)$ adjoint matrix. Appending $T^0 = N^{-1/2}\mathbf{1}_N$ yields an orthonormal basis of $\mathfrak{u}(N)$ with completeness $\sum_{a=0}^{N^2-1} (T^a)_i{}^j (T^a)_k{}^l = \delta_i^l \delta_k^j$. Let $\Cyc_n \subset S_n$ be the set of $(n-1)!$ cyclic permutations of $\{1, \dots, n\}$, identifying $(i_1, i_2, \dots, i_n)$ with the cycle $\alpha \in \Cyc_n$ sending $i_m \mapsto i_{m+1}$ (with $i_{n+1} \equiv i_1$). In the Parke--Taylor single-trace decomposition~\cite{PT,MPX},
\begin{equation}
\A_n^{\mathrm{MHV}}(\mathbf{a}; r^-, s^-; \Lambda) = \langle rs \rangle^4 \sum_{\alpha = (i_1 \cdots i_n) \in \Cyc_n} \frac{\Tr(T^{a_{i_1}} T^{a_{i_2}} \cdots T^{a_{i_n}})}{\langle i_1 i_2 \rangle \langle i_2 i_3 \rangle \cdots \langle i_n i_1 \rangle}.
\label{eq:PT-trace}
\end{equation}
If any external leg $q$ carries the $\mathrm{U}(1)$ generator $T^0 \propto \mathbf{1}_N$, it commutes with all other generators, so summing over the $n - 1$ cyclic insertions of leg $q$ into a fixed $(n-1)$-cycle $(j_1, \dots, j_{n-1})$ telescopes to zero. For instance, at $n = 4$ with $(j_1, j_2, j_3) = (1, 2, 3)$ and $q = 4$, multiplying by $(z_2 - z_1)(z_3 - z_2)(z_1 - z_3)$ gives
\begin{equation}
\begin{aligned}
\sum_{m=1}^{3} \frac{z_{j_{m+1}} - z_{j_m}}{(z_4 - z_{j_m})(z_{j_{m+1}} - z_4)}
&= \left(\frac{1}{z_4 - z_1} - \frac{1}{z_4 - z_2}\right) + \left(\frac{1}{z_4 - z_2} - \frac{1}{z_4 - z_3}\right) \\
&\quad + \left(\frac{1}{z_4 - z_3} - \frac{1}{z_4 - z_1}\right) = 0,
\end{aligned}
\label{eq:u1-decouple}
\end{equation}
and the same telescoping identity holds for every $n \ge 3$. Consequently $\A_n^{\mathrm{MHV}} = 0$ whenever any leg carries $T^0$, so every term in the $\mathfrak{u}(N)^n$ sum with at least one $T^0$ external color vanishes, and summing over $\mathbf{a} \in \mathfrak{su}(N)^n$ equals summing over $\mathbf{a} \in \mathfrak{u}(N)^n$.

We now pass from the physical squared modulus~\eqref{eq:intro-Wmhv} to its unique rational continuation on $X_n$ and factor out the helicity sum and little-group scales. On the real physical Lorentzian locus $\tilde\lambda_i = \chi_i \lambda_i^*$ with incoming/outgoing energy signs $\chi_i \in \{\pm 1\}$, our determinant bracket convention $\langle ij \rangle = \det(\lambda_i, \lambda_j)$, $[ij] = \det(\tilde\lambda_i, \tilde\lambda_j)$ obeys
\begin{equation}
\langle ij \rangle^* = \det(\lambda_i^*, \lambda_j^*) = \det(\chi_i \tilde\lambda_i, \chi_j \tilde\lambda_j) = +\chi_i \chi_j [ij],
\label{eq:bracket-conj}
\end{equation}
while Hermiticity of $T^a$ reverses every trace: $\Tr(T^{a_{i_1}}\cdots T^{a_{i_n}})^* = \Tr(T^{a_{i_n}}\cdots T^{a_{i_1}})$. In the complex conjugate of~\eqref{eq:PT-trace}, $(\chi_r \chi_s)^4 = +1$ and every leg $j_m$ appears twice in the denominator ($\chi_{j_m}^2 = +1$), so all energy signs $\chi_i$ cancel. Defining the rational conjugate amplitude $\overline{\A}_n^{\mathrm{MHV}}(\mathbf{a}; r^-, s^-; \Lt)$ by replacing each $\langle ij \rangle$ with $[ij]$ and reversing each color trace extends $|\A_n^{\mathrm{MHV}}|^2$ uniquely from the physical real locus to $\A_n^{\mathrm{MHV}}(\Lambda)\,\overline{\A}_n^{\mathrm{MHV}}(\Lt)$ on $X_n$~\cite{Zhang2026}; once complexified on $X_n$, $\Lambda$ and $\Lt$ (hence $z$ and $\tilde z$) vary independently, and the bar denotes this rational function of $\Lt$ rather than complex conjugation. Substituting~\eqref{eq:affine-chart} gives $\langle rs \rangle^4 [rs]^4 = s_{rs}^4$ and a universal denominator factor $\prod_{i=1}^n \omega_i^{-2}\tilde\omega_i^{-2} = \prod_{i=1}^n \zeta_i^{-2}$, yielding
\begin{equation}
W_n^{\mathrm{MHV}}(\Lambda, \Lt; N) = H(\Lambda, \Lt)\,\Biggl(\prod_{i=1}^n \zeta_i^{-2}\Biggr)\,F_n(N; z, \tilde z), \qquad H(\Lambda, \Lt) \equiv \sum_{1 \le r < s \le n} s_{rs}^4.
\label{eq:W-factorized}
\end{equation}
All helicity and little-group dependence therefore factors out of $W_n^{\mathrm{MHV}}$, reducing our analysis to the stripped rational core $F_n(N; z, \tilde z)$.

The color sum defining $F_n(N; z, \tilde z)$ can now be evaluated in closed form as a permutation sum for both even and odd $n$. Write $\PT(\alpha; z) \equiv \prod_{i=1}^n (z_{\alpha(i)} - z_i)^{-1}$ and $\A_n(\mathbf{a}; z) \equiv \sum_{\alpha = (i_1 \cdots i_n) \in \Cyc_n} \Tr(T^{a_{i_1}}\cdots T^{a_{i_n}})\,\PT(\alpha; z)$. Pairing $\A_n(\mathbf{a}; z)$ with the trace-reversed sum $\sum_{\gamma = (j_1 \cdots j_n) \in \Cyc_n} \Tr(T^{a_{j_n}}\cdots T^{a_{j_1}})\,\PT(\gamma; \tilde z)$ and contracting over $\mathbf{a} \in \mathfrak{u}(N)^n$ via $\mathrm{U}(N)$ completeness glues fundamental index loops along $\gamma\alpha^{-1}$, contributing one factor of $N$ per disjoint cycle. Separately, reindexing $\beta \equiv \gamma^{-1} = (j_n, \dots, j_1)$ un-reverses the trace in $\A_n(\mathbf{a}; \tilde z)$ while negating all $n$ differences in $\PT(\beta; \tilde z) = (-1)^n \PT(\gamma; \tilde z)$. Combining both identities gives
\begin{equation}
F_n(N; z, \tilde z) = \sum_{\alpha, \gamma \in \Cyc_n} N^{c(\gamma\alpha^{-1})}\,\PT(\alpha; z)\,\PT(\gamma; \tilde z) = (-1)^n \sum_{\mathbf{a} \in \mathfrak{su}(N)^n} \A_n(\mathbf{a}; z)\,\A_n(\mathbf{a}; \tilde z),
\label{eq:Fn-def}
\end{equation}
where $c(\rho)$ counts the disjoint cycles of $\rho \in S_n$. (The $(-1)^n$ in the second equality compensates for writing the un-reversed $\A_n(\mathbf{a}; \tilde z)$ instead of the trace-reversed conjugate; on the real physical locus $X_n^{\R, \boldsymbol{\chi}}$, both expressions equal the positive squared sum with $+1$ sign, as checked at $n = 4, 5, 6$ in Appendix~\ref{app:checks}.)

Three structural properties follow from~\eqref{eq:Fn-def}:
\begin{itemize}
\item \emph{Definite $N$-parity:} Because $\alpha$ and $\gamma$ are $n$-cycles of sign $(-1)^{n-1}$, $\gamma\alpha^{-1}$ is even, so $c(\gamma\alpha^{-1}) \equiv n \pmod 2$ and $F_n(N) = \sum_{j=0}^{\lfloor n/2 \rfloor} N^{n - 2j} F_n^{(j)}(z, \tilde z)$ obeys $F_n(-N) = (-1)^n F_n(N)$.
\item \emph{Factor of $(N^2 - 1)$:} $\mathrm{U}(1)$ decoupling gives $F_n(1) \equiv 0$, and parity then forces $F_n(-1) \equiv 0$, so $(N^2 - 1)$ divides $F_n(N)$ for all $n \ge 3$.
\item \emph{Leading-color Hamiltonian-cycle core:} The leading-$N^n$ coefficient comes from $\gamma = \alpha$ ($c(\mathrm{id}) = n$):
\begin{equation}
F_n^{\mathrm{LC}}(z, \tilde z) \equiv F_n^{(0)}(z, \tilde z) = \sum_{\alpha \in \Cyc_n} \prod_{i=1}^n \frac{1}{(z_{\alpha(i)} - z_i)(\tilde z_{\alpha(i)} - \tilde z_i)} = \HC_n(K),
\label{eq:Fn-LC}
\end{equation}
where $K_{ij} = [(z_j - z_i)(\tilde z_j - \tilde z_i)]^{-1}$ for $i \ne j$ ($K_{ii} = 0$) and $\HC_n(M) \equiv \sum_{\alpha \in \Cyc_n} \prod_{i=1}^n M_{i,\alpha(i)}$ is the Hamiltonian-cycle polynomial.
\end{itemize}
Thus leading color is a Hamiltonian-cycle polynomial evaluated on the rank-constrained matrix $K$. Contrast~\eqref{eq:Fn-LC} with Borchardt's Cauchy-matrix identity~\cite{Borchardt1857}: for a single Cauchy matrix $C_{ij} = (x_i - y_j)^{-1}$, the permanent collapses to a determinant ratio,
\begin{equation}
\Perm(C) = \frac{\det(C \circ C)}{\det(C)},
\label{eq:borchardt}
\end{equation}
placing $\Perm(C)$ in $\mathrm{VP}$. By contrast, $K$ is the Hadamard product of two independent Cauchy kernels in $z$ and $\tilde z$, and $F_n^{\mathrm{LC}}$ restricts to single $n$-cycles, escaping Borchardt's collapse. Defining $W_n^{\mathrm{MHV,LC}}(\Lambda, \Lt) \equiv H(\Lambda, \Lt)\bigl(\prod_i \zeta_i^{-2}\bigr) F_n^{\mathrm{LC}}(z, \tilde z)$ gives the starting point for our leading-color reduction in Section~\ref{sec:leading-color}.

\subsection{Complexity Model and Assumptions}
\label{sec:assumptions}

Every theorem and corollary in this draft relies on four assumptions stated here once and referenced below:
\begin{enumerate}
\item[\textbf{(A1)}] \textbf{Tree-level four-dimensional Yang--Mills MHV amplitudes.} We study tree-level $n$-gluon MHV amplitudes~\eqref{eq:PT-trace} in four-dimensional $\mathrm{SU}(N)$ Yang--Mills theory, omitting momentum-independent coupling and averaging constants.
\item[\textbf{(A2)}] \textbf{Rational arithmetic circuit model.} Following~\cite{BCS97,Ohl2023DAG} and~\cite{Zhang2026} (Supplemental Material Section~S4), a rational circuit $C$ of size $S$ over $\C$ computes a rational function $f \in \C(X_n)$ by a sequence of $S$ binary gates $+, -, \times, /$ starting from the $4n$ spinor entries $(\Lambda, \Lt)$ and free complex constants. Intermediate degrees are unrestricted, and no division gate may divide by a rational function vanishing identically on $X_n$.
\item[\textbf{(A3)}] \textbf{Border complexity over Laurent series.} For a polynomial $P(X) \in \C[X_1, \dots, X_b]$, its border complexity $\underline{L}(P)$ is the minimum size of a division-free circuit over $\C((\varepsilon))$ whose output $F(\varepsilon, X) \in \C[[\varepsilon]][X]$ is regular at $\varepsilon = 0$ and satisfies $F(0, X) = P(X)$~\cite{Burgisser2004,Burgisser2026,IkenmeyerSanyal2022}. In our reductions, all base-field scalars lie in $\C(\varepsilon)$ and cost zero arithmetic gates.
\item[\textbf{(A4)}] \textbf{Conditional lower-bound hypothesis (used only in Section~\ref{sec:physical}).} Theorems~\ref{thm:leading-color} and~\ref{thm:fixed-N} are unconditional algebraic border reductions. Excluding polynomial-size circuits and real decision trees in Corollary~\ref{cor:vnp-exclusion} assumes Valiant's border conjecture $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$~\cite{Valiant,Burgisser2026}. None of our theorems or Corollary~\ref{cor:vnp-exclusion} relies on unrefereed 2026 lower-bound preprints; Remark~\ref{rem:superpoly} notes conditionally how quantitative rates from preprints cited in~\cite{Zhang2026} would transfer if validated.
\end{enumerate}
Separating (A1)--(A3) from (A4) keeps Sections~\ref{sec:leading-color}--\ref{sec:fixed-N} purely unconditional.

\subsection{Collinear Leg Padding (Factor $2N$ per Added Gluon)}
\label{sec:padding}

Both main theorems construct permanent embeddings at a base multiplicity $n_0$ and extend them to every integer $n \ge n_0$ by attaching extra collinear gluons. The following lemma proves that each added collinear gluon multiplies $F_n(N)$ by $2N$ and $F_n^{\mathrm{LC}}$ by $2$.

\begin{lemma}[Collinear Leg Padding]
\label{lem:padding-general}
For every integer $n \ge 4$ and every integer $N \ge 2$, attaching leg $n + 1$ collinearly to leg $n$ via $z_{n+1} = z_n + \eta$ and $\tilde z_{n+1} = \tilde z_n + \eta$ satisfies
\begin{equation}
\lim_{\eta \to 0} \eta^2\,F_{n+1}\bigl(N; (z, z_n + \eta), (\tilde z, \tilde z_n + \eta)\bigr) = 2N\,F_n(N; z, \tilde z),
\label{eq:2N-padding}
\end{equation}
and matching the $N^{n+1}$ coefficient yields $\lim_{\eta \to 0} \eta^2 F_{n+1}^{\mathrm{LC}} = 2 F_n^{\mathrm{LC}}$. Whenever leg $n$ is not among the four momentum-conservation pivots in~\eqref{eq:mom-cons}, assigning leg $n + 1$ a fixed generic scale $\zeta_{n+1}$ and re-solving~\eqref{eq:mom-cons} for the untouched pivots keeps the padded configuration on $X_{n+1}$.
\end{lemma}

\begin{proof}
We derive~\eqref{eq:2N-padding} from two-gluon collinear factorization of~\eqref{eq:PT-trace} and the adjoint Casimir identity~\eqref{eq:suN-norm}. As $\eta \to 0$ with $z_{n+1} = z_n + \eta$, an $(n+1)$-cycle produces an $\eta^{-1}$ pole in $\A_{n+1}(\mathbf{a}; z)$ if and only if legs $n$ and $n+1$ are adjacent. For any fixed cyclic order $(\dots, u, n, v, \dots)$ of $\{1, \dots, n\}$, inserting leg $n+1$ after $n$ gives $+\eta^{-1}(z_n - z_u)^{-1}(z_v - z_n)^{-1}$ multiplying $\Tr(\cdots T^{a_n} T^{a_{n+1}} \cdots)$, while inserting it before $n$ gives the opposite sign multiplying $\Tr(\cdots T^{a_{n+1}} T^{a_n} \cdots)$. Combining both orders replaces $T^{a_n} T^{a_{n+1}} - T^{a_{n+1}} T^{a_n} = i \sum_e F^{a_n a_{n+1} e} T^e$:
\begin{equation}
\lim_{\eta \to 0} \eta\,\A_{n+1}(a_1, \dots, a_n, a_{n+1}; z, z_n + \eta) = i \sum_{e=1}^{N^2 - 1} F^{a_n a_{n+1} e}\,\A_n(a_1, \dots, a_{n-1}, e; z).
\label{eq:collinear-A}
\end{equation}
Substituting~\eqref{eq:collinear-A} into $F_{n+1}(N) = (-1)^{n+1}\sum_{\mathbf{a}} \A_{n+1}(\mathbf{a}; z)\A_{n+1}(\mathbf{a}; \tilde z)$ and contracting over $a_n, a_{n+1}$ via $\sum_{a,b} F^{abe} F^{abe'} = 2N\,\delta^{ee'}$ gives
\begin{equation}
\lim_{\eta \to 0} \eta^2 F_{n+1}(N)
= (-1)^{n+1}(i^2) \sum_{e, e' = 1}^{N^2 - 1} (2N\,\delta^{ee'}) \sum_{a_1, \dots, a_{n-1}} \A_n(\dots, e; z)\,\A_n(\dots, e'; \tilde z) = 2N\,F_n(N),
\label{eq:collinear-F}
\end{equation}
because $(-1)^{n+1}(i^2) = (-1)^n$. Extracting the $N^{n+1}$ coefficient gives $\lim_{\eta \to 0} \eta^2 F_{n+1}^{\mathrm{LC}} = 2 F_n^{\mathrm{LC}}$, and leaving the four pivot coordinates untouched preserves $\det M_{4\times 4} \ne 0$ on $X_{n+1}$. Intuitively, $2N$ is the adjoint Casimir of two collinear gluons fusing into one, and leading color retains the factor $2$.
\end{proof}

Table~\ref{tab:notation-global} collects the global notation introduced so far; the fixed-$\mathrm{SU}(N)$ operator notation is summarized in Table~\ref{tab:notation-fixedN} at the start of Section~\ref{sec:color-algebra}.

\begin{table}[tbp]
\centering
\caption{Global notation used throughout Sections~\ref{sec:setup}--\ref{sec:physical}. Fixed-$\mathrm{SU}(N)$ multi-leaf notation is listed separately in Table~\ref{tab:notation-fixedN}.}
\label{tab:notation-global}
\footnotesize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.0cm}@{}}
\toprule
Symbol & Meaning \\
\midrule
$X_n, X_n^{\R,\boldsymbol{\chi}}$ & Complexified spinor variety $\{\Lambda \Lt = 0\} \subset \mathbb{A}^{4n}$ and its real physical Lorentzian locus ($\tilde\lambda_i = \chi_i \lambda_i^*$, Section~\ref{sec:physical}). \\
$z_i, \tilde z_i, \omega_i, \zeta_i$ & Dense chart coordinates $\lambda_i = \omega_i(1, z_i)^t$, $\tilde\lambda_i = (\zeta_i/\omega_i)(1, \tilde z_i)^t$ with invariant scale $\zeta_i = \omega_i \tilde\omega_i$. \\
$W_n^{\mathrm{MHV}}, W_n^{\mathrm{MHV,LC}}$ & Color- and helicity-summed tree-level MHV gluon weight at $\mathrm{SU}(N)$ and its leading-$N^n$ coefficient. \\
$F_n(N; z, \tilde z), F_n^{\mathrm{LC}}$ & Stripped MHV rational core~\eqref{eq:Fn-def} and leading-color Hamiltonian-cycle core~\eqref{eq:Fn-LC}. \\
$H(\Lambda, \Lt)$ & Universal MHV helicity sum $\sum_{1 \le r < s \le n} s_{rs}^4$ with $s_{rs} = \langle rs \rangle [rs]$. \\
$\Cyc_n, \PT(\alpha; z)$ & Set of $(n-1)!$ cyclic permutations of $\{1, \dots, n\}$ and Parke--Taylor denominator $\prod_{i=1}^n (z_{\alpha(i)} - z_i)^{-1}$. \\
$\Perm_k(X), \HC_k(X)$ & Matrix permanent $\sum_{\pi \in S_k}\prod_i X_{i,\pi(i)}$ and Hamiltonian-cycle polynomial $\sum_{\pi \in \Cyc_k}\prod_i X_{i,\pi(i)}$. \\
$S_n^{\mathrm{MHV}}, S_n^{\mathrm{LC}}, \underline{L}(P)$ & Rational-circuit size for $W_n^{\mathrm{MHV}}$ or $W_n^{\mathrm{MHV,LC}}$ on $X_n$, and division-free border complexity of $P$. \\
$T^a, F^{abc}, (\Tadj^e)_{xy}$ & Fundamental generators $\Tr(T^a T^b) = \delta^{ab}$, structure constants $[T^a, T^b] = i F^{abc} T^c$, and adjoint matrices $(\Tadj^e)_{xy} \equiv F^{xey}$. \\
\bottomrule
\end{tabular}
\end{table}

%======================================================================
\section{Strategy of the Proofs and Worked $\mathrm{SU}(2)$ Example}
\label{sec:strategy}
%======================================================================

Before stating formal lemmas, we outline both proof architectures around Figures~\ref{fig:leading-color}--\ref{fig:iff-gadget}. Both theorems start from the factorized weight~\eqref{eq:W-factorized} and diverge into two collinear constructions:
\begin{center}
\fbox{\parbox{0.94\textwidth}{\small
\textbf{End-to-End Proof Roadmap:}\\[3pt]
$\bullet$ \textbf{Branch 1 (Leading Color, Thm.~\ref{thm:leading-color}):}\quad
Strip prefactor from $W_n^{\mathrm{MHV,LC}}$ $\longrightarrow$ Hamiltonian-cycle core $F_n^{\mathrm{LC}} = \HC_n(K)$ $\longrightarrow$ three-scale collinear lock ($\epsilon_1 \ll \epsilon_2 \ll \epsilon_3$) isolates $\HC_k(X)$ $\longrightarrow$ division elimination gives border circuit for $\HC_k$.\\[4pt]
$\bullet$ \textbf{Branch 2 (Fixed $\mathrm{SU}(N)$, Thm.~\ref{thm:fixed-N}):}\quad
Strip prefactor from $W_n^{\mathrm{MHV}}(N)$ $\longrightarrow$ independent collinear trees $(T_z, T_{\tilde z})$ build a tunable color grid $\longrightarrow$ leading site perturbation extracts $\alpha$-permanent ($\alpha = N^2 - 1$) $\longrightarrow$ 3-vertex gadget reduces to $\Perm_k(X)$ $\longrightarrow$ division elimination gives border circuit for $\Perm_k$.
}}
\end{center}
Because $F_n(N; z, \tilde z)$ treats the holomorphic coordinates $z$ and antiholomorphic coordinates $\tilde z$ independently on $X_n$, both branches operate using two-particle collinear poles alone.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_leading_color_cluster.pdf}
\caption{Three-scale hierarchical cluster reduction for leading-color MHV scattering (Theorem~\ref{thm:leading-color}, shown for $k = 3$, $n_0 = 18$). \textbf{(a)} Holomorphic $z$-clusters at scale $\epsilon_1 \ll 1$: the $k^2 + 3k$ gluons group into $k$ blue row clusters $\mathcal{R}_i = \{e_i, s_{i1}, \dots, s_{ik}\}$ near $R_i$ and $k$ gold column-pair clusters $\mathcal{U}_j = \{c_j, w_j\}$ near $U_j$. Achieving the maximal $\epsilon_1^{-(k^2+k)}$ pole forces every surviving cycle to traverse each $\mathcal{R}_i$ as one contiguous path $P_i$ and each $\mathcal{U}_j$ as one edge $c_j \to w_j$. \textbf{(b)} Antiholomorphic $\tilde z$-clusters at $\epsilon_2 \ll \epsilon_3 \ll 1$: red boxes group columns ($\tilde z \approx C_j$), while the dashed box splits doors at $\tilde z \approx D_0 + \epsilon_3 d_j$ into $k$ green $\epsilon_2$-pairs $\{w_j, e_j\}$. Requiring all $2k$ inter-cluster edges to carry $\epsilon_2^{-1}$ locks every door edge $w_j \to e_j$ and forces the row exits $s_{i,\pi(i)} \to c_{\pi(i)}$ (carrying $X_{i,\pi(i)}$) to form one $k$-cycle $\pi \in \Cyc_k$.}
\label{fig:leading-color}
\end{figure}

\subsection{Leading Color: Three-Stage Pole Selection}

In the leading-color limit~\eqref{eq:Fn-LC}, $F_n^{\mathrm{LC}} = \HC_n(K)$ already sums over directed Hamiltonian cycles weighted by $K_{uv} = [(z_v - z_u)(\tilde z_v - \tilde z_u)]^{-1}$. One cannot encode an arbitrary $k \times k$ matrix $X$ into $K_{uv}$ on $k$ legs, because $K$ depends on only $2k$ coordinates rather than $k^2$ independent entries. We therefore use $n_0 = k^2 + 3k$ gluons: one grid site $s_{ij}$ per matrix entry $X_{ij}$, accompanied by $k$ row entrances $e_i$, $k$ column bridges $c_j$, and $k$ doors $w_j$ (Figure~\ref{fig:leading-color}).

A three-scale iterated limit—first $\epsilon_1 \to 0$, then $\epsilon_2 \to 0$, and finally $\epsilon_3 \to 0$—forces surviving cycles onto $\HC_k(X)$ at leading pole order. In the $z$-plane, each row $\{e_i, s_{i1}, \dots, s_{ik}\}$ collapses into a cluster $\mathcal{R}_i$ of size $k + 1$ at scale $\epsilon_1$, and each pair $\{c_j, w_j\}$ forms a cluster $\mathcal{U}_j$ of size $2$ (Figure~\ref{fig:leading-color}a); maximizing the $\epsilon_1$-pole forces every surviving cycle to sweep through each $\mathcal{R}_i$ as one contiguous path $P_i$ and each $\mathcal{U}_j$ as one edge. In the $\tilde z$-plane, vertices inside each $z$-cluster stay $O(1)$-separated, so all $\epsilon_2^{-1}$ poles must come from the $2k$ inter-cluster edges (Figure~\ref{fig:leading-color}b); splitting doors by $\epsilon_3 d_j$ locks each $w_j$ uniquely to $e_j$ at scale $\epsilon_2$, forcing every row path $P_i$ to exit at a single site $s_{i,\pi(i)}$ jumping to $c_{\pi(i)}$ with weight $X_{i,\pi(i)}$ along one $k$-cycle $\pi \in \Cyc_k$. Finally, taking $\epsilon_3 \to 0$ removes all $d_i$-dependence from the internal row paths, making the product of internal path weights independent of $\pi$.

\subsection{Fixed $\mathrm{SU}(N)$: Independent Two-Tree Color Engineering}

At a fixed gauge group $\mathrm{SU}(N)$, the leading-color cluster construction breaks down because subleading terms $N^{c(\gamma\alpha^{-1})}$ allow the holomorphic ordering $\alpha$ and antiholomorphic ordering $\gamma$ to differ. Even at $k = 2$ ($n_0 = 10$), $\alpha$ can stay inside the $z$-clusters (gaining $\epsilon_1^{-6}$) while $\gamma$ stays inside the $\tilde z$-clusters (gaining $\epsilon_2^{-6}$ instead of $\epsilon_2^{-4}$, overwhelming the leading-color pole by $\epsilon_2^{-2}$, and by $\epsilon_2^{-(k^2-k)}$ for general $k \ge 2$). The fixed-$\mathrm{SU}(N)$ proof must therefore engineer color contractions directly through a four-stage pipeline:
\begin{equation}
\begin{aligned}
\text{nested collinear limits} &\;\longrightarrow\; \text{leaf-glued two-tree graph } G \;\longrightarrow\; \text{local switches } (I_{\mathrm{grid}}, K_{\mathrm{bridge}}) \\
&\;\longrightarrow\; m \times m \text{ grid } \bigl(\Perm_m^{(N^2-1)}\bigr) \;\longrightarrow\; \text{3-vertex gadget } (\Perm_k).
\end{aligned}
\label{eq:fixedN-pipeline}
\end{equation}
Each external gluon acts as a shared leaf joining one branch of a holomorphic collinear tree $T_z$ to one branch of an independent antiholomorphic tree $T_{\tilde z}$, forming a bipartite color network $G = T_z \cup_{\mathrm{leaves}} T_{\tilde z}$ whose contraction we steer directly.

Independent nested collinear limits along two rooted trees turn $F_n(N)$ into an arbitrary two-tree color contraction. By~\eqref{eq:collinear-A}, taking a nested collinear limit of three gluons $(1, 2, 3)$ in $z$ fuses their color matrices into $i F^{a_1 a_2 a_3}$ inside $\A(\mathbf{a}; z)$, and doing the same in $\tilde z$ produces $i F^{a_1 a_2 a_3}$ inside $\A(\mathbf{a}; \tilde z)$; summing over $a_1, a_2, a_3$ yields $\sum F^{a_1 a_2 a_3} F^{a_1 a_2 a_3} = 2N(N^2 - 1)$. More generally, taking collinear limits along any rooted tree $T_z$ in $z$ and an independent rooted tree $T_{\tilde z}$ in $\tilde z$ extracts
\begin{equation}
F_n(N; z, \tilde z) \;\longrightarrow\; (\text{nonzero kinematic prefactor}) \times C_N\bigl(T_z \cup_{\mathrm{leaves}} T_{\tilde z}\bigr),
\label{eq:strategy-twotree}
\end{equation}
where $T_z \cup_{\mathrm{leaves}} T_{\tilde z}$ glues each external leaf $\ell \in \{1, \dots, n\}$ of $T_z$ to the same leaf of $T_{\tilde z}$, and $C_N(\cdot)$ sums over all $n$ shared leaf colors.

\begin{figure}[tp]
\centering
\includegraphics[width=0.98\textwidth]{figures/fig2_twotree_color_grid.pdf}
\caption{Fixed-$\mathrm{SU}(N)$ multi-leaf color algebra and tree-merged grid (Theorem~\ref{thm:fixed-N}). \textbf{(a)} Top: wire diagram of the local cluster $G_r(w, \tilde w)$ joining a horizontal $T_z$ spine $(a_0, a_\infty)$ (blue solid) and a vertical $T_{\tilde z}$ spine $(b_0, b_\infty)$ (red dashed) across $r$ shared external leaves (green) permuted by $\rho = \sigma^{-1}\tau$; middle and right boxes show the two target switches $I_{\mathrm{grid}}$ (straight-through crossing, singlet only) and $K_{\mathrm{bridge}}$ (wire reconnection across trees, all channels equal). Bottom strip: replacing two disconnected boundary leaves by one $K_{\mathrm{bridge}}$ vertex merges both trees while preserving the color contraction. \textbf{(b)} The $2 \times 2$ grid of sites $W_{ij}(t)$ joined horizontally by $T_z$ chains $H_0, H_1$ and vertically by $T_{\tilde z}$ chains $V_0, V_1$, capped by antisymmetric cubic vertices $R_0, R_1$ and $C_0, C_1$ linked by green external wires. The three gold bridges $b_0, b_*, b_2$ merge each side into one linear chain rooted at $b_*$, placing four $X$-independent pivots $p_1, p_2, p_3, p_4$ in the four macroscopic quadrants $(Z_0, Z_1) \times (\tilde Z_0, \tilde Z_1)$.}
\label{fig:twotree-grid}
\end{figure}

Three building blocks turn~\eqref{eq:strategy-twotree} into $\Perm_k(X)$ at every fixed $N \ge 2$ (Figures~\ref{fig:twotree-grid} and~\ref{fig:iff-gadget}):
\begin{enumerate}
\item \textbf{Local multi-leaf color switches (Figure~\ref{fig:twotree-grid}a).} Gluing a vertex of $T_z$ to a vertex of $T_{\tilde z}$ across $r$ shared leaves ($r = 3$ for $N = 2$; $r = 4$ for $N \ge 3$) yields an operator $G_r(w, \tilde w)$ on the four spine wires $(a_0, a_\infty; b_0, b_\infty)$. Tuning the local coordinates $(w, \tilde w)$ steers its eigenvalues across the channels of $\adj \otimes \adj$, realizing either the crossing-identity switch $I_{\mathrm{grid}} = \delta^{a_0 a_\infty}\delta^{b_0 b_\infty}$ or the bridge merger $K_{\mathrm{bridge}} = \delta^{a_0 b_0}\delta^{a_\infty b_\infty}$.
\item \textbf{Tree-merged grid extracting the $\alpha$-permanent (Figure~\ref{fig:twotree-grid}b).} Placing $m^2$ perturbed site switches $W_{ij}(t) = c_I I_{\mathrm{grid}} + t Y_{ij} A_1 + \cdots$ between antisymmetric cubic row and column caps ($R_i, C_j$) and inserting $2m - 1$ copies of $K_{\mathrm{bridge}}$ rooted at $b_*$ forces every surviving $O(t^m)$ term to perturb one site per row and column, because an unperturbed cap contracts into $\sum_a F^{a a r_i} = 0$. Closing the external wires weights each cycle of $\pi \in S_m$ by $\dim(\adj) = N^2 - 1$, isolating $\Perm_m^{(N^2-1)}(Y)$.
\item \textbf{Eliminating the cycle weight $\alpha = N^2 - 1$ (Figure~\ref{fig:iff-gadget}).} Gluing $k^2$ copies of a 3-vertex directed gadget $H_3(\alpha)$ onto a $2k$-vertex cyclic spine projects $\Perm_{3k^2+2k}^{(\alpha)}(Y(X))$ onto a nonzero multiple of $\Perm_k(X)$ with no extra border limits.
\end{enumerate}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/fig3_iff_gadget.pdf}
\caption{Three-vertex rational ``if and only if'' (IFF) gadget reducing $\Perm_{3k^2+2k}^{(\alpha)}$ to $\Perm_k$ for every $\alpha \in \C \setminus \{0, -1\}$ (Lemma~\ref{lem:iff-gadget}). \textbf{(a)} The 3-vertex directed graph $H_3(\alpha)$ on $\{a, b, c\}$ with external ports at $a, b$ and internal vertex $c$ carrying self-loop weight $1/\alpha$. All five mixed or swapped boundary states cancel, leaving only inactive ($\mathtt{00}$, weight $-\alpha(\alpha+1)$) and parallel two-port ($\mathtt{11}_{\mathrm{par}}$, weight $+1$). \textbf{(b)} Gluing $k^2$ copies $G_{ij}$ onto a $2k$-vertex cyclic spine $L_0 \to \cdots \to L_{k-1} \to R_0 \to \cdots \to R_{k-1} \to L_0$ (shown for $k = 2$, $\pi = (0\,1)$) forces every surviving cover into one external $4k$-cycle carrying $\prod_i X_{i,\pi(i)}$ and one cycle factor $\alpha$.}
\label{fig:iff-gadget}
\end{figure}

\subsection{Worked Example: $25$-Gluon $\mathrm{SU}(2)$ Extraction of a $2 \times 2$ $\alpha$-Permanent}
\label{sec:worked-su2}

To make the general-$N$ construction concrete before proving any abstract lemmas, we walk through the smallest fixed-$\mathrm{SU}(N)$ grid: $N = 2$, $r = 3$, and $m = 2$ (Figure~\ref{fig:twotree-grid}b). For $\mathrm{SU}(2)$, the adjoint is the 3-dimensional vector representation ($\dim \adj = 3$), with structure constants $F^{abc} = \sqrt{2}\,\varepsilon^{abc}$ and decomposition $\mathbf{3} \otimes \mathbf{3} = \mathbf{1} \oplus \mathbf{3} \oplus \mathbf{5}$.

First, we tune a local cluster of $r = 3$ shared gluons so that its four-wire color tensor acts either as a straight-through crossing ($I_{\mathrm{grid}}$) or as a wire reconnection across trees ($K_{\mathrm{bridge}}$). Summing over the $3$ shared gluon colors produces
\begin{equation}
G_3(w, \tilde w) = \sum_{\sigma, \tau \in S_3} \PT(0, w_\sigma, \infty)\,\PT(0, \tilde w_\tau, \infty)\,B_{\sigma^{-1}\tau},
\end{equation}
acting with three scalar eigenvalues $(\lambda_{\mathbf{1}}, \lambda_{\mathbf{3}}, \lambda_{\mathbf{5}})$. Fixing $w = (1, 2, -1/3)$ leaves two free coordinates $(\tilde w_1, \tilde w_2)$ whose solutions are found numerically and certified in Section~\ref{sec:color-algebra} (and algebraically in Appendix~\ref{app:birdtrack}). Setting $\lambda_{\mathbf{3}} = \lambda_{\mathbf{5}} = 0$ gives the real root $\tilde w^* \approx (1, 0.2983, 0.1360)$ where $G_3 = c_I(2)\,I_{\mathrm{grid}}$, with $c_I(2) = \lambda_{\mathbf{1}}/3 \approx 1764.4$ and nonzero vector-channel slope $\beta_a(2) = \partial_{w_1}\lambda_{\mathbf{3}} \approx -584.4$. Setting $\lambda_{\mathbf{3}} = \lambda_{\mathbf{5}} = \lambda_{\mathbf{1}}$ gives the complex root $\tilde w^{\mathrm{br}} \approx (1, 0.7484 - 0.5250i, 0.4783 - 0.0649i)$ where $G_3 = c_K(2)\,K_{\mathrm{bridge}}$, with complex common eigenvalue $c_K(2) \approx 104.83 - 151.90\,i$ and magnitude $|c_K(2)| \approx 184.56$.

Next, we assemble the $2 \times 2$ grid $G_2$ of Figure~\ref{fig:twotree-grid}b using $25$ external gluons: $12$ leaves on the four sites $W_{ij}$, $9$ leaves on the three bridges $b_0, b_*, b_2$, and $4$ untouched boundary leaves $h_{\mathrm{left}}(0)$, $v_{\mathrm{bot}}(1)$, $\mathrm{wire}(0)$, and $\mathrm{wire}(1)$. Each bridge acts as $c_K(2)\,\delta^{a_0 b_0}\delta^{a_\infty b_\infty}$, restoring the original wires up to $c_K(2)^3$. Perturbing $w_1 \mapsto w_1^* + t Y_{ij}$ at site $(i, j)$ gives $W_{ij}(t) = c_I(2)\,I_{\mathrm{grid}} + t Y_{ij} A_1 + O(t^2)$. At orders $t^0$ and $t^1$, at least one row or column has no $t$-insertion; its two sites carry $I_{\mathrm{grid}}$ and contract its cubic cap into $\sum_{a=1}^3 \varepsilon^{a a r} = 0$. At order $t^2$, only the two permutations of $\{0, 1\}$ survive:
\begin{itemize}
\item For $\pi = \mathrm{id}$ (perturbing $W_{00}$ and $W_{11}$), the antisymmetric caps project $A_1$ onto $\mathbf{3}$, yielding $(4\beta_a(2))^2 \delta^{r_0 c_0}\delta^{r_1 c_1} Y_{00} Y_{11}$; closing $r_0 = c_0$ and $r_1 = c_1$ sums two independent $\mathrm{SU}(2)$ loops, giving $3^2 Y_{00} Y_{11} = 9 Y_{00} Y_{11}$.
\item For $\pi = (0\,1)$ (perturbing $W_{01}$ and $W_{10}$), the same projection yields $(4\beta_a(2))^2 \delta^{r_0 c_1}\delta^{r_1 c_0} Y_{01} Y_{10}$; closing the wires forms one loop $r_0 = r_1$, giving $3^1 Y_{01} Y_{10} = 3 Y_{01} Y_{10}$.
\end{itemize}
Summing both permutations yields
\begin{equation}
C_{\mathrm{grid}}(2, 2)\,(9 Y_{00} Y_{11} + 3 Y_{01} Y_{10}) = C_{\mathrm{grid}}(2, 2)\,\Perm_2^{(3)}(Y)
\end{equation}
inside a $25$-gluon collinear limit of $F_{25}(N = 2)$. In Theorem~\ref{thm:fixed-N}, the same grid runs at size $m = 3k^2 + 2k$ on the gadget matrix $Y(X)$ of Lemma~\ref{lem:iff-gadget} to extract $\Perm_k(X)$.

\subsection{From Ordered Limits to Division-Free Border Circuits}

In both main theorems, a final algebraic step converts a rational circuit $C$ of size $S_n$ on $X_n$ into a division-free border circuit over $\C(\varepsilon)$ of size $O((S_n + n^2)(k + 1)^2)$~\cite{Strassen,Kaltofen1987,Burgisser2004,Zhang2026}. Three ingredients achieve this (proved in Appendix~\ref{app:division}): shifting all $4n - 4$ free chart coordinates by $\delta_{\mathrm{reg}}\,c_{\mathrm{gen}}$ taken to zero first keeps every intermediate division gate of $C$ nonzero; collapsing the ordered small scales to powers $(\varepsilon^{a_1}, \dots, \varepsilon^{a_J})$ of one parameter $\varepsilon$ preserves the iterated limit at zero gate cost because $\varepsilon^{a_j} \in \C(\varepsilon)$ are free scalars; and expanding $X \mapsto a + u(X - a)$ around a generic center $a$ through degree $d = k$ in $u$ eliminates all divisions at cost $O((k+1)^2)$ per gate.

%======================================================================
\section{Leading-Color and Parametric-$N$ Border Hardness}
\label{sec:leading-color}
%======================================================================

This section proves Theorem~\ref{thm:leading-color} and Corollary~\ref{cor:parametric-N}, showing that the leading-color MHV gluon weight $W_n^{\mathrm{MHV,LC}}$—and hence any parametric-$N$ circuit for $W_n^{\mathrm{MHV}}$—embeds $\HC_k$ at $n \ge k^2 + 3k$.

\begin{theorem}[Leading-Color MHV Border $\mathrm{VNP}$-Hardness]
\label{thm:leading-color}
For every integer $k \ge 2$ and every multiplicity $n \ge k^2 + 3k$, let $S_n^{\mathrm{LC}}$ be the size of any rational circuit computing $W_n^{\mathrm{MHV,LC}}(\Lambda, \Lt)$ on $X_n$. Then the $k \times k$ Hamiltonian-cycle polynomial $\HC_k(X)$ admits a division-free border circuit over $\C(\varepsilon)$ of size
\begin{equation}
\underline{L}\bigl(\HC_k\bigr) \le C_1\,(S_n^{\mathrm{LC}} + n^2)\,(k + 1)^2,
\label{eq:thm1-bound}
\end{equation}
for an absolute constant $C_1 > 0$ independent of $n$ and $k$. Since $\HC_k$ is $\mathrm{VNP}$-complete over $\C$~\cite{Valiant,BCS97,Burgisser2026} (nontrivial for $k \ge 3$, with $\Perm_{k'}$ a polynomial-size $p$-projection of $\HC_k$ for $k = O((k')^2)$),~\eqref{eq:thm1-bound} establishes an unconditional border $\mathrm{VNP}$-hardness reduction to $W_n^{\mathrm{MHV,LC}}$.
\end{theorem}

\begin{corollary}[Parametric-$N$ MHV Border $\mathrm{VNP}$-Hardness]
\label{cor:parametric-N}
Suppose either (i) a rational circuit of size $S_n^{\mathrm{param}}$ computes $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ on $X_n$ with $N$ as an algebraic input, or (ii) circuits of size at most $S_n^{\mathrm{param}}$ compute $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N_q)$ at $\lfloor n/2 \rfloor + 1$ distinct integers $N_1, \dots, N_{\lfloor n/2 \rfloor + 1} \ge 2$. Then for all $k \ge 2$ and $n \ge k^2 + 3k$,
\begin{equation}
\underline{L}\bigl(\HC_k\bigr) \le C_1'\,\bigl(n\,S_n^{\mathrm{param}} + n^2\bigr)\,(k + 1)^2.
\label{eq:cor-param}
\end{equation}
\end{corollary}

Corollary~\ref{cor:parametric-N} follows from Theorem~\ref{thm:leading-color}: by Section~\ref{sec:spinor-color}, $N^{-n} W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ is a polynomial of degree $\lfloor n/2 \rfloor$ in $N^{-2}$ with constant term $W_n^{\mathrm{MHV,LC}}$, so Lagrange interpolation over $\lfloor n/2 \rfloor + 1$ distinct integers extracts $W_n^{\mathrm{MHV,LC}}$ in $O(n\,S_n^{\mathrm{param}})$ gates.

\subsection{Three-Scale Hierarchical Cluster Configuration}
\label{sec:lc-config}

We arrange $n_0 \equiv k^2 + 3k$ gluons ($k \ge 2$) into four families—grid sites $s_{ij}$, row entrances $e_i$, doors $w_j$, and column bridges $c_j$—summarized in Table~\ref{tab:lc-vertices}. Fix pairwise-distinct real cluster centers $R_1, \dots, R_k, U_1, \dots, U_k \in \R$ ($2k$ values in $z$) and $C_1, \dots, C_k, D_0 \in \R$ ($k + 1$ values in $\tilde z$). Fix pairwise-distinct real door shifts $d_1, \dots, d_k$, local offsets $\xi_j \ne \mu_j$ and $\delta_j \ne \theta_j$, and arbitrary real constants $\nu_j$.

To inject $X_{ij}$ on the exit edge $s_{ij} \to c_j$, we encode $X_{ij}^{-1}$ into the $\epsilon_2$-offset of $\tilde z_{s_{ij}}$. For generic $X$ outside the proper Zariski-closed union of $\{X_{ij} = 0\}$ and the column-collision hyperplanes $\{(R_i - U_j) X_{ij} = (R_{i'} - U_j) X_{i'j}\}$ ($i \ne i'$), define
\begin{equation}
b_{ij}(X) \equiv \nu_j + \frac{1}{(R_i - U_j)\,X_{ij}},
\label{eq:bij-def}
\end{equation}
so that within each column $j$ the offsets $b_{1j}, \dots, b_{kj}, \nu_j$ are pairwise distinct, and assign spinor coordinates with three small scales $\epsilon_1 \ll \epsilon_2 \ll \epsilon_3 \ll 1$:
\begin{equation}
\begin{aligned}
s_{ij}:&\quad z_{s_{ij}} = R_i + \epsilon_1 C_j, & \tilde z_{s_{ij}} &= C_j + \epsilon_2 b_{ij}(X), \\
e_i:&\quad z_{e_i} = R_i + \epsilon_1 D_0, & \tilde z_{e_i} &= D_0 + \epsilon_3 d_i + \epsilon_2 \delta_i, \\
w_j:&\quad z_{w_j} = U_j + \epsilon_1 \xi_j, & \tilde z_{w_j} &= D_0 + \epsilon_3 d_j + \epsilon_2 \theta_j, \\
c_j:&\quad z_{c_j} = U_j + \epsilon_1 \mu_j, & \tilde z_{c_j} &= C_j + \epsilon_2 \nu_j.
\end{aligned}
\label{eq:lc-coords}
\end{equation}
Computing all $k^2$ reciprocals in~\eqref{eq:bij-def} costs $k^2$ division gates in our rational circuit over $\C(\varepsilon)$. Because the limiting function $\HC_k(X)$ is a degree-$k$ polynomial, division elimination in Appendix~\ref{app:division} removes every division—including those in $b_{ij}(X)$—to produce a division-free border circuit valid for all $X \in \C^{k \times k}$.

\begin{table}[tbp]
\centering
\caption{The four gluon families in the leading-color cluster configuration~\eqref{eq:lc-coords} ($n_0 = k^2 + 3k$).}
\label{tab:lc-vertices}
\footnotesize
\begin{tabular}{@{}llll>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Vertex & Count & $z$-cluster ($\epsilon_1$) & $\tilde z$-cluster ($\epsilon_2, \epsilon_3$) & Role in the cycle lock \\
\midrule
$s_{ij}$ & $k^2$ & Row $\mathcal{R}_i$ ($R_i$) & Column $C_j$ & Matrix site; exit edge $s_{ij} \to c_j$ injects $X_{ij}$. \\
$e_i$ & $k$ & Row $\mathcal{R}_i$ ($R_i$) & Door $D_0 + \epsilon_3 d_i$ & Row entrance; locked to $w_i$ by $\epsilon_2^{-1}$ pole. \\
$w_j$ & $k$ & Pair $\mathcal{U}_j$ ($U_j$) & Door $D_0 + \epsilon_3 d_j$ & Column door; routes $c_j \to w_j \to e_j$. \\
$c_j$ & $k$ & Pair $\mathcal{U}_j$ ($U_j$) & Column $C_j$ & Column bridge; receives unique exit $s_{i,j} \to c_j$. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Cluster-Traversal Lemma and Proof of Theorem~\ref{thm:leading-color}}

Multiplying $F_{n_0}^{\mathrm{LC}}(z, \tilde z) = \sum_{\sigma \in \Cyc_{n_0}} \prod_v K_{v, \sigma(v)}$ by $\epsilon_1^{k^2+k}\epsilon_2^{2k}$ and taking the iterated limit $\epsilon_1 \to 0$, then $\epsilon_2 \to 0$, then $\epsilon_3 \to 0$ annihilates every cycle that fails to maximize both pole orders.

\begin{lemma}[Cluster-Traversal Lemma]
\label{lem:cluster-traversal}
On the $n_0 = k^2 + 3k$ configuration~\eqref{eq:lc-coords} at generic $X$, taking first $\epsilon_1 \to 0$, then $\epsilon_2 \to 0$, and finally $\epsilon_3 \to 0$ yields
\begin{equation}
\lim_{\epsilon_3 \to 0}\;\lim_{\epsilon_2 \to 0}\;\lim_{\epsilon_1 \to 0}\;\epsilon_1^{k^2 + k}\,\epsilon_2^{2k}\,F_{n_0}^{\mathrm{LC}}(z, \tilde z) = 2\,C_k\,\HC_k(X),
\label{eq:cluster-limit}
\end{equation}
where the nonzero constant prefactor is
\begin{equation}
C_k \equiv \prod_{j=1}^k \frac{P_j}{(\xi_j - \mu_j)(D_0 - C_j)(\delta_j - \theta_j)(R_j - U_j)},
\label{eq:Ck-def}
\end{equation}
with $P_j > 0$ defined in~\eqref{eq:Pj-def}.
\end{lemma}

\begin{proof}
We determine the leading pole of every directed Hamiltonian cycle $\sigma \in \Cyc_{n_0}$ in three steps: maximizing the $\epsilon_1$-pole order, maximizing the $\epsilon_2$-pole order among survivors, and evaluating the $\epsilon_3 \to 0$ limit.

\emph{Step 1: Maximal $\epsilon_1$-pole order.} Partition the $n_0$ vertices into $2k$ disjoint $z$-clusters: $k$ row clusters $\mathcal{R}_i = \{e_i, s_{i,1}, \dots, s_{i,k}\}$ of size $k + 1$ near $R_i$, and $k$ pair clusters $\mathcal{U}_j = \{c_j, w_j\}$ of size $2$ near $U_j$. Because all $2k$ centers $R_i, U_j$ are distinct, an edge $(u \to v)$ contributes an $\epsilon_1^{-1}$ pole if and only if $u$ and $v$ lie in the same $z$-cluster. Since $\sigma$ is one Hamiltonian cycle visiting $2k \ge 4$ clusters, it must exit every cluster at least once; at most $|\mathcal{C}| - 1$ edges of $\sigma$ lie inside any cluster $\mathcal{C}$, with equality if and only if $\sigma$ traverses $\mathcal{C}$ as one contiguous directed path. Summing over all $2k$ clusters gives
\begin{equation}
\operatorname{ord}_{\epsilon_1^{-1}}\!\Biggl(\prod_v K_{v, \sigma(v)}\Biggr) \le \sum_{i=1}^k \bigl((k+1) - 1\bigr) + \sum_{j=1}^k (2 - 1) = k^2 + k.
\label{eq:eps1-bound}
\end{equation}
Equality holds if and only if each $\mathcal{U}_j$ is traversed as one edge ($c_j \to w_j$ or $w_j \to c_j$) and each $\mathcal{R}_i$ as one contiguous directed Hamiltonian path $P_i$ of $k$ internal edges. Thus $\epsilon_1 \to 0$ isolates cycles entering and leaving each of the $2k$ clusters once.

\emph{Step 2: Maximal $\epsilon_2$-pole order among $\epsilon_1$-maximal cycles.} Suppose $\sigma$ achieves~\eqref{eq:eps1-bound}. Inside each row cluster $\mathcal{R}_i$, the $k + 1$ vertices have distinct leading $\tilde z$-coordinates $\{C_1, \dots, C_k, D_0\}$, so $\tilde z_{e_i} - \tilde z_{s_{i,j}} = D_0 - C_j + O(\epsilon_3) = \Theta(1)$ and $\tilde z_{s_{i,j}} - \tilde z_{s_{i,j'}} = C_j - C_{j'} + O(\epsilon_2) = \Theta(1)$. Inside each $\mathcal{U}_j$, $\tilde z_{w_j} - \tilde z_{c_j} = D_0 - C_j + O(\epsilon_3) = \Theta(1)$. Hence no internal edge of any $z$-cluster produces an $\epsilon_2^{-1}$ pole, and all $\epsilon_2^{-1}$ poles must arise from the $2k$ inter-cluster edges. This gives the bound $\epsilon_2^{-2k}$, attained if and only if every inter-cluster edge carries $\epsilon_2^{-1}$.

We now determine which inter-cluster edges carry $\epsilon_2^{-1}$. Because $\sigma$ uses one internal edge between $c_j$ and $w_j$ inside $\mathcal{U}_j$, each vertex $c_j$ and $w_j$ has one incident inter-cluster edge. Since $d_1, \dots, d_k$ are distinct and $\epsilon_2 \ll \epsilon_3$, the unique vertex outside $\mathcal{U}_j$ matching $\tilde z_{w_j} = D_0 + \epsilon_3 d_j + \epsilon_2 \theta_j$ to $O(\epsilon_2)$ is $e_j$ (every $e_i$ with $i \ne j$ differs by $\epsilon_3(d_j - d_i) \gg \epsilon_2$), so $w_j$ must join $e_j$. This fixes $e_i$ as one endpoint of each row path $P_i$, leaving one free endpoint $s_{i, \pi(i)} \in \mathcal{R}_i \setminus \{e_i\}$ per row and one free bridge $c_j$ per column. Since $\tilde z_{c_j} = C_j + \epsilon_2 \nu_j$, the only inter-cluster neighbors of $c_j$ at distance $O(\epsilon_2)$ are grid sites in column $j$; matching all $k$ bridges therefore forces $i \mapsto \pi(i)$ to be a bijection $\pi \in S_k$. Contracting each cluster into a node yields the alternating sequence
\begin{equation}
\mathcal{R}_i \;\xleftrightarrow{s_{i,\pi(i)} - c_{\pi(i)}}\; \mathcal{U}_{\pi(i)} \;\xleftrightarrow{w_{\pi(i)} - e_{\pi(i)}}\; \mathcal{R}_{\pi(i)}.
\label{eq:cluster-chain}
\end{equation}
Because $\sigma$ is a single Hamiltonian cycle, this cluster graph must be connected, forcing $\pi \in \Cyc_k$ to be a single $k$-cycle traversed either forward ($\cdots \to e_i \xrightarrow{P_i} s_{i,\pi(i)} \to c_{\pi(i)} \to w_{\pi(i)} \to e_{\pi(i)} \to \cdots$) or in global reverse.

\emph{Step 3: Orientation doubling, path factorization, and $\epsilon_3 \to 0$.} Reversing $\sigma$ negates all $n_0$ differences in $z$ and in $\tilde z$, multiplying its weight by $(-1)^{2n_0} = +1$; both global orientations therefore contribute equally, supplying the factor $2$. In the forward orientation for a fixed $\pi \in \Cyc_k$, each internal edge of $P_i$ from $e_i$ to $s_{i,j}$ ($j = \pi(i)$) has $z$-difference $\epsilon_1(v_{r+1} - v_r)$ and $\tilde z$-difference $(v_{r+1} - v_r) + O(\epsilon_3)$, where $v_0 = D_0$, $v_k = C_j$, and $(v_1, \dots, v_{k-1})$ permutes $\{C_u : u \ne j\}$. Taking $\epsilon_1 \to 0$, then $\epsilon_2 \to 0$, and then $\epsilon_3 \to 0$, the sum over all $(k-1)!$ internal paths in row $i$ approaches $\epsilon_1^{-k} P_j$, where
\begin{equation}
P_j \equiv \sum_{\substack{(v_0, \dots, v_k):\, v_0 = D_0,\, v_k = C_j \\ \{v_1, \dots, v_{k-1}\} = \{C_u : u \ne j\}}} \prod_{r=0}^{k-1} \frac{1}{(v_{r+1} - v_r)^2} > 0
\label{eq:Pj-def}
\end{equation}
depends only on $j$, so $\prod_{i=1}^k P_{\pi(i)} = \prod_{j=1}^k P_j > 0$ factors out independently of $\pi$. Each edge $c_j \to w_j$ gives $[\epsilon_1(\xi_j - \mu_j)(D_0 - C_j)]^{-1}$ and each door edge $w_j \to e_j$ gives $[\epsilon_2(\delta_j - \theta_j)(R_j - U_j)]^{-1}$, while each exit edge $s_{i,j} \to c_j$ cancels the sign $(U_j - R_i) = -(R_i - U_j)$ and injects $X_{ij}$:
\begin{equation}
K_{s_{i,j}, c_j} = \frac{1}{(U_j - R_i)\,\epsilon_2\bigl(\nu_j - b_{ij}(X)\bigr)} = \frac{1}{(U_j - R_i)\,\epsilon_2\bigl(-[(R_i - U_j)X_{ij}]^{-1}\bigr)} = \epsilon_2^{-1}\,X_{ij}.
\label{eq:Xij-edge}
\end{equation}
Multiplying all $n_0$ edges over $i = 1, \dots, k$ and summing over $\pi \in \Cyc_k$ and both orientations establishes~\eqref{eq:cluster-limit}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:leading-color}]
We lift~\eqref{eq:lc-coords} onto $X_{n_0}$ using four existing pivot legs, pad to arbitrary $n \ge n_0$, and eliminate divisions.

\emph{Step 1: Zero-extra-leg pivot lift onto $X_{n_0}$.} For $k \ge 2$, choose the four grid sites $P = \{s_{1,1}, s_{1,2}, s_{2,1}, s_{2,2}\}$ as pivots in~\eqref{eq:mom-cons}. Because grid sites carry no $\epsilon_3$-dependence, their $4 \times 4$ matrix $M_{4\times 4} = (1, z_p, \tilde z_p, z_p \tilde z_p)_{p \in P}$ satisfies
\begin{equation}
\det M_{4\times 4} = (R_2 - R_1)^2 (C_2 - C_1)^2 + O(\epsilon_1, \epsilon_2) \ne 0.
\label{eq:lc-pivot}
\end{equation}
Solving~\eqref{eq:mom-cons} determines $\zeta_P$ linearly from the $n_0 - 4 \ge 6$ free non-pivot scales $\zeta_i$ ($i \notin P$), placing~\eqref{eq:lc-coords} on $X_{n_0}$ (with $\omega_i = 1$). Each limiting pivot scale $\zeta_p^{(0)}$ is a nonzero linear functional of $\zeta_{\mathrm{non\text{-}piv}}$, so generic choices make every $\zeta_p^{(0)} \ne 0$. To verify that the limiting helicity polynomial $H_0(\zeta) = \sum_{r<s} \bigl[\zeta_r^{(0)} \zeta_s^{(0)} (z_r^{(0)} - z_s^{(0)})(\tilde z_r^{(0)} - \tilde z_s^{(0)})\bigr]^4$ does not vanish identically, set $\zeta_{w_1} = 1$ at $(U_1, D_0)$ and all other non-pivot scales to $0$. Solving~\eqref{eq:mom-cons} yields four real nonzero pivot scales—for instance $\zeta_{s_{1,1}}^{(0)} = -\frac{(R_2 - U_1)(C_2 - D_0)}{(R_2 - R_1)(C_2 - C_1)} \ne 0$. Since all leading coordinates $R_i, U_j, C_j, D_0$ are real, every term $s_{rs}^4$ in $H_0$ is nonnegative and the pair $(w_1, s_{1,1})$ is positive. Hence $H_0(\zeta) \not\equiv 0$, so a generic fixed choice ensures $H(\Lambda, \Lt) \to H_0 \ne 0$ and $\zeta_p \to \zeta_p^{(0)} \ne 0$.

\emph{Step 2: Collinear padding and division elimination.} Attach $p = n - n_0$ extra legs collinearly to a fixed non-pivot leg (such as $c_1$) with nested scales $\eta_p \ll \cdots \ll \eta_1$ taken to zero before $\epsilon_1, \epsilon_2, \epsilon_3$. By Lemma~\ref{lem:padding-general}, this multiplies $F_{n_0}^{\mathrm{LC}}$ by $2^p$ while keeping the four pivots untouched on $X_n$. Given a rational circuit $C$ of size $S_n^{\mathrm{LC}}$ computing $W_n^{\mathrm{MHV,LC}}$ on $X_n$, dividing out $H(\Lambda, \Lt)\prod_i \zeta_i^{-2}$, regularizing all $4n - 4$ chart coordinates by $\delta_{\mathrm{reg}}$, collapsing $(\delta_{\mathrm{reg}}, \eta_p, \dots, \eta_1, \epsilon_1, \epsilon_2, \epsilon_3)$ to one border parameter $\varepsilon$, and applying division elimination at degree $d = k$ (Appendix~\ref{app:division}) produces a division-free border circuit over $\C(\varepsilon)$ for $\HC_k(X)$ of size $O\bigl((S_n^{\mathrm{LC}} + n^2)(k + 1)^2\bigr)$.
\end{proof}

%======================================================================
\section{Multi-Leaf Color Algebra and All-$N$ Certified Operators}
\label{sec:color-algebra}
%======================================================================

Why do we need multi-leaf color clusters for fixed $\mathrm{SU}(N)$? If every internal vertex of $T_z$ and $T_{\tilde z}$ were cubic ($r = 1$), each vertex would have zero continuous local coordinates and no dials to tune a crossing into a grid identity or bridge merger. Grouping $r$ shared external gluons onto a matched vertex pair $(v_z, v_{\tilde z})$ ($r = 3$ for $\mathrm{SU}(2)$, $r = 4$ for $N \ge 3$) provides $2r - 2$ continuous coordinates $(w, \tilde w)$ that steer the color tensor across the channels of $\adj \otimes \adj$. This section proves multi-leaf two-tree factorization with recursive relative scales (Lemma~\ref{lem:multileaf}), derives the universal birdtrack spectrum using $\mathrm{SU}(N) \rtimes \Z_2^C$ symmetry (Lemma~\ref{lem:birdtrack}), and states the all-$N$ operator certification (Proposition~\ref{prop:krawczyk}). Table~\ref{tab:notation-fixedN} summarizes the specialized notation for Sections~\ref{sec:color-algebra}--\ref{sec:fixed-N}.

\begin{table}[tbp]
\centering
\caption{Notation for the fixed-$\mathrm{SU}(N)$ two-tree color construction (Sections~\ref{sec:color-algebra}--\ref{sec:fixed-N}).}
\label{tab:notation-fixedN}
\footnotesize
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.0cm}@{}}
\toprule
Symbol & Meaning \\
\midrule
$T_z, T_{\tilde z}, G$ & Rooted holomorphic and antiholomorphic collinear trees and their leaf-glued graph $G = T_z \cup_{\mathrm{leaves}} T_{\tilde z}$. \\
$\rho_v, \varepsilon_v, L_z(v)$ & Relative scale of vertex $v$ to its parent, absolute scale $\varepsilon_v = \prod_{u \in \mathrm{path}(\mathrm{root}\to v)} \rho_u$, and leaf count in subtree $T_z(v)$. \\
$\PT(0, w_\sigma, \infty)$ & Open half-ladder factor $\bigl[w_{\sigma(0)} \prod_{q=0}^{r-2}(w_{\sigma(q+1)} - w_{\sigma(q)})\bigr]^{-1}$ with spine legs at $0$ and $\infty$. \\
$B_\rho, G_r(w, \tilde w)$ & $r$-leaf color operator~\eqref{eq:Bpi-def} ($\rho \in S_r$) and local collinear operator~\eqref{eq:Gr-def} on $(a_0, a_\infty; b_0, b_\infty)$. \\
$I_{\mathrm{grid}}, K_{\mathrm{bridge}}$ & Crossing-identity switch $\delta^{a_0 a_\infty}\delta^{b_0 b_\infty} = (N^2-1)P_{\mathbf{1}}$ and bridge-merger switch $\delta^{a_0 b_0}\delta^{a_\infty b_\infty} = \sum_R P_R$. \\
$\delta, \lambda_R(G_r; N)$ & Color parameter $\delta \equiv 1/N^2$ and $t$-channel eigenvalue on $R \in \{\mathbf{1}, \adj_a, \adj_s, \mathbf{S}_+, \mathbf{S}_-, \mathbf{A}_+\}$. \\
$\beta_a(N)$ & Antisymmetric-adjoint response slope $\partial_{w_1}\lambda_{\adj_a}(G_r)|_{(w^*(N), \tilde w^*(N))} \ne 0$. \\
$\Perm_m^{(\alpha)}(Y)$ & Cycle-weighted $\alpha$-permanent $\sum_{\pi \in S_m} \alpha^{c(\pi)} \prod_{i=0}^{m-1} Y_{i, \pi(i)}$ (at $\alpha = N^2 - 1$). \\
$H_3(\alpha), Y(X)$ & Three-vertex rational IFF gadget~\eqref{eq:H3-def} and $(3k^2+2k)\times(3k^2+2k)$ matrix projecting $\Perm_{3k^2+2k}^{(\alpha)}$ onto $\Perm_k(X)$. \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Multi-Leaf Two-Tree Factorization and Recursive Relative Scales}

Two-tree graphs arise when we take independent collinear limits along a rooted tree $T_z$ in $z$ and a rooted tree $T_{\tilde z}$ in $\tilde z$ sharing $n$ external leaf labels $\{1, \dots, n\}$. Gluing each external leaf $\ell$ of $T_z$ to the same leaf of $T_{\tilde z}$ produces a bipartite multigraph $G = T_z \cup_{\mathrm{leaves}} T_{\tilde z}$ whose internal vertices have degree either $3$ (cubic vertices) or $r + 2$ (gadget vertices with incoming spine child $0$, outgoing parent $\infty$, and $r$ shared external leaves).

To obtain a tunable four-index color operator from a multi-leaf cluster, consider a matched pair of gadget vertices $(v_z, v_{\tilde z})$ sharing $r$ external leaves $e_0, \dots, e_{r-1}$ (Figure~\ref{fig:twotree-grid}a). Let $(a_0, a_\infty)$ be the horizontal $T_z$ spine indices and $(b_0, b_\infty)$ the vertical $T_{\tilde z}$ spine indices. For each permutation $\rho \in S_r$, define the $t$-channel color operator $B_\rho \in \End(\adj \otimes \adj)$ using the adjoint matrices $(\Tadj^e)_{xy} \equiv F^{xey}$ (not the fundamental generators $T^e$):
\begin{equation}
(B_\rho)^{a_0, a_\infty;\, b_0, b_\infty} \equiv \sum_{e_0, \dots, e_{r-1} = 1}^{N^2 - 1} \bigl(\Tadj^{e_0} \Tadj^{e_1} \cdots \Tadj^{e_{r-1}}\bigr)_{a_0 a_\infty}\,\bigl(\Tadj^{e_{\rho(0)}} \Tadj^{e_{\rho(1)}} \cdots \Tadj^{e_{\rho(r-1)}}\bigr)_{b_0 b_\infty}.
\label{eq:Bpi-def}
\end{equation}
Weighting each $T_z$ leaf ordering $\sigma \in S_r$ by the open half-ladder factor $\PT(0, w_\sigma, \infty) \equiv \bigl[w_{\sigma(0)} \prod_{q=0}^{r-2} (w_{\sigma(q+1)} - w_{\sigma(q)})\bigr]^{-1}$ and each $T_{\tilde z}$ ordering $\tau \in S_r$ by $\PT(0, \tilde w_\tau, \infty)$ defines the local multi-leaf operator
\begin{equation}
G_r(w, \tilde w)^{a_0, a_\infty;\, b_0, b_\infty} \equiv \sum_{\sigma, \tau \in S_r} \PT(0, w_\sigma, \infty)\,\PT(0, \tilde w_\tau, \infty)\,\bigl(B_{\sigma^{-1}\tau}\bigr)^{a_0, a_\infty;\, b_0, b_\infty}.
\label{eq:Gr-def}
\end{equation}
Notice that the permutation product $\rho = \sigma^{-1}\tau$ is distinct from $\tau\sigma^{-1}$ for $r \ge 3$. Thus all local kinematics enter $G_r(w, \tilde w)$ through scalar Parke--Taylor weights multiplying finitely many universal color operators $B_\rho$.

At every non-root gadget vertex, the spine child sits at local coordinate $0$ and the parent sits effectively at $\infty$. At the shared root vertex $v_{\mathrm{root}}$ of both trees, the two spine subtrees instead sit at finite macroscopic centers $Z_0 \ne Z_1$ in $z$ and $\tilde Z_0 \ne \tilde Z_1$ in $\tilde z$; placing the $r$ root leaves at Möbius-mapped points sends $(0, \infty) \mapsto (Z_0, Z_1)$ so $v_{\mathrm{root}}$ realizes the same operator $G_r$. Moreover, parametrizing each non-root cluster scale recursively as a product of relative parent-child ratios $\rho_v$ removes all collision divisors through the origin, making the stripped amplitude holomorphic on a full product polydisc in $(\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}}, t)$.

\begin{lemma}[Multi-Leaf Two-Tree Factorization and Relative-Scale Polydisc Analyticity]
\label{lem:multileaf}
Let $G = T_z \cup_{\mathrm{leaves}} T_{\tilde z}$ be a leaf-glued two-tree graph with $n$ leaves, where both $T_z$ and $T_{\tilde z}$ are rooted at the same gadget vertex $v_{\mathrm{root}}$ (with spine subtrees $U_1, U_2$ in $T_z$, spine subtrees $V_1, V_2$ in $T_{\tilde z}$, and $r$ shared root leaves). Assign coordinates recursively from the root downward as follows:
\begin{enumerate}
\item At $v_{\mathrm{root}}$, place the centers of $U_1, U_2$ at distinct $Z_0, Z_1 \in \C$, and place the $r$ root leaves at the Möbius-mapped points
\begin{equation}
Z_{\mathrm{root}, \ell} \equiv \mu_z(w_\ell^{\mathrm{root}}) = \frac{Z_0 + \gamma w_\ell^{\mathrm{root}} Z_1}{1 + \gamma w_\ell^{\mathrm{root}}} \qquad (\ell = 0, \dots, r - 1),
\label{eq:mobius-root}
\end{equation}
with $\gamma \in \C^*$ chosen so $1 + \gamma w_\ell^{\mathrm{root}} \ne 0$ for all $\ell$ (and analogously $\tilde Z_0, \tilde Z_1$, $\tilde Z_{\mathrm{root}, \ell} = \mu_{\tilde z}(\tilde w_\ell^{\mathrm{root}})$ in $T_{\tilde z}$).
\item To every non-root internal vertex $v \in V_{\mathrm{int}}(T_z) \setminus \{v_{\mathrm{root}}\}$, assign a relative scale $\rho_v$ and define its absolute scale recursively along the path from $v_{\mathrm{root}}$ to $v$ by
\begin{equation}
\varepsilon_v \equiv \prod_{u \in \mathrm{path}(v_{\mathrm{root}} \to v)} \rho_u \qquad (\varepsilon_{v_{\mathrm{root}}} \equiv 1).
\label{eq:rel-scales}
\end{equation}
With center $Z_v$ inherited from its parent slot, place the spine child of $v$ at center $Z_v$ and its $r$ leaves at $Z_v + \varepsilon_v w_\ell^{(v)}$ (for a cubic vertex, place its two children at $Z_v$ and $Z_v + \varepsilon_v$), where all local coordinates $w_0^{(v)}, \dots, w_{r-1}^{(v)}$ are nonzero and pairwise distinct; assign independent relative scales $\tilde\rho_{\tilde v}$ and coordinates $\tilde w^{(\tilde v)}$ to $T_{\tilde z}$ identically.
\end{enumerate}
Let $L_z(v)$ denote the number of external leaves in the subtree $T_z(v)$ rooted at $v$ (and $L_{\tilde z}(\tilde v)$ in $T_{\tilde z}(\tilde v)$). When local coordinates vary holomorphically as $w^{(v)}(t) = w^{*(v)} + t\,\Delta w^{(v)}$ within a compact non-colliding neighborhood of $(w^*, \tilde w^*)$, the stripped function
\begin{equation}
\widetilde{F}_n(\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}}, t) \equiv \Biggl(\prod_{v \ne v_{\mathrm{root}}} \rho_v^{L_z(v) - 1}\Biggr) \Biggl(\prod_{\tilde v \ne v_{\mathrm{root}}} \tilde\rho_{\tilde v}^{L_{\tilde z}(\tilde v) - 1}\Biggr) F_n\bigl(N; z(\boldsymbol{\rho}, t), \tilde z(\tilde{\boldsymbol{\rho}})\bigr)
\label{eq:stripped-polydisc}
\end{equation}
is holomorphic on a uniform product polydisc $\{|\rho_v| < \eta_0,\; |\tilde\rho_{\tilde v}| < \eta_0,\; |t| < \tau_0\}$. Its value at $\boldsymbol{\rho} = \tilde{\boldsymbol{\rho}} = 0$ equals a nonzero scalar prefactor times the color contraction $C_N(G; t)$ in which every cubic vertex contributes $i F^{a_0 a_1 a_\infty}$ and every gadget vertex $v$ (including $v_{\mathrm{root}}$, with $U_1 \leftrightarrow 0$, $U_2 \leftrightarrow \infty$ and $V_1 \leftrightarrow 0$, $V_2 \leftrightarrow \infty$) contributes $G_r(w^{(v)}(t), \tilde w^{(v)})$. In particular, extracting the Taylor coefficient $[t^m]$ commutes identically with sending $\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}} \to 0$.
\end{lemma}

\begin{proof}
We establish relative-scale polydisc holomorphicity first, then evaluate the limit $\boldsymbol{\rho} = \tilde{\boldsymbol{\rho}} = 0$ by half-ladder contraction and Möbius invariance.

\emph{Step 1: Relative-scale factorization and polydisc holomorphicity.} Pick any two distinct leaves $a \ne b$ of $T_z$, and let $v = \mathrm{lca}(a, b)$ be their lowest common ancestor in $T_z$. Because $a$ and $b$ lie in distinct child branches of $v$, their coordinates share the identical center $Z_v$ and separate at scale $\varepsilon_v$:
\begin{equation}
z_a - z_b = \varepsilon_v\,\Delta_{a,b}(\boldsymbol{\rho}, t),
\label{eq:lca-diff}
\end{equation}
where $\Delta_{a,b}(\boldsymbol{\rho}, t)$ equals the leading local separation at $v$ ($Z_a^{(0)} - Z_b^{(0)}$ if $v = v_{\mathrm{root}}$, or $w_{a|v}(t) - w_{b|v}(t)$ if $v \ne v_{\mathrm{root}}$) plus a polynomial in the descendant relative scales $\{\rho_u : u \text{ strict descendant of } v\}$ vanishing at $\boldsymbol{\rho} = 0$. Since all leading separations are nonzero on a compact ball $|t| \le \tau_0$, choosing $\eta_0 > 0$ small enough bounds $|\Delta_{a,b}(\boldsymbol{\rho}, t)|$ uniformly away from zero on $\{|\rho_u| < \eta_0, |t| < \tau_0\}$ for every pair $a \ne b$.

Now expand $\PT(\alpha; z) = \prod_{i=1}^n (z_{\alpha(i)} - z_i)^{-1}$ for any cyclic ordering $\alpha \in \Cyc_n$. A factor $\rho_v^{-1}$ enters $(z_{\alpha(i)} - z_i)^{-1}$ via~\eqref{eq:rel-scales} if and only if $v$ lies on $\mathrm{path}(v_{\mathrm{root}} \to \mathrm{lca}(i, \alpha(i)))$, which holds if and only if both $i$ and $\alpha(i)$ belong to the subtree $T_z(v)$. Let $d_v(\alpha)$ count edges $(i \to \alpha(i))$ of $\alpha$ with both endpoints in $T_z(v)$. Since $\alpha$ is a single Hamiltonian cycle on $n > L_z(v)$ leaves, it must exit $T_z(v)$ at least once, forcing $d_v(\alpha) \le L_z(v) - 1$ for every non-root vertex $v$ simultaneously, with equality if and only if the leaves of $T_z(v)$ form one contiguous block in $\alpha$. Multiplying $\PT(\alpha; z)$ by $\prod_{v \ne v_{\mathrm{root}}} \rho_v^{L_z(v) - 1}$ therefore leaves only nonnegative powers $\prod_v \rho_v^{L_z(v) - 1 - d_v(\alpha)}$ times $\prod_i \Delta_{i,\alpha(i)}(\boldsymbol{\rho}, t)^{-1}$. Applying the same argument to $\PT(\gamma; \tilde z)$ proves that~\eqref{eq:stripped-polydisc} is holomorphic on $\{|\rho_v| < \eta_0, |\tilde\rho_{\tilde v}| < \eta_0, |t| < \tau_0\}$, with zero collision divisors. Hence $[t^m]$ commutes identically with $\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}} \to 0$.

\emph{Step 2: Half-ladder limit and color contraction.} Setting $\boldsymbol{\rho} = \tilde{\boldsymbol{\rho}} = 0$ annihilates every cycle $\alpha$ unless $d_v(\alpha) = L_z(v) - 1$ for every non-root $v$, i.e., every subtree $T_z(v)$ is contiguous in $\alpha$. Working upward from the deepest internal vertices via the Del Duca--Dixon--Maltoni half-ladder identity~\cite{DDM} (iterating~\eqref{eq:collinear-A}), each $(r+2)$-point cluster with incoming spine child $a_0$ at $0$, parent $a_\infty$ at $\infty$, and $r$ leaves at $w_0, \dots, w_{r-1}$ collapses to
\begin{equation}
\A_{r+2}(a_0, e_0, \dots, e_{r-1}, a_\infty; 0, w, \infty) = i^{r} \sum_{\sigma \in S_r} \PT(0, w_\sigma, \infty)\,\bigl(\Tadj^{e_{\sigma(0)}}\cdots \Tadj^{e_{\sigma(r-1)}}\bigr)_{a_0 a_\infty},
\label{eq:ddm-local}
\end{equation}
reducing to $i F^{a_0 a_1 a_\infty}$ for a cubic vertex ($r = 1, w_0 = 1$). Contracting matched $T_z$ and $T_{\tilde z}$ ladders over their $r$ shared leaves $e_0, \dots, e_{r-1}$ and relabeling $f_q \equiv e_{\sigma(q)}$ gives $e_{\tau(q)} = f_{(\sigma^{-1}\tau)(q)}$, producing $i^{2r} G_r(w, \tilde w)$. Across any $n$-leaf tree with internal vertex degrees $d_v$, handshaking gives $\sum_v (d_v - 2) = n - 2$; multiplying $i^{d_v - 2}$ over both trees yields $(i^{n-2})^2 = (-1)^n$, canceling the $(-1)^n$ in~\eqref{eq:Fn-def}.

\emph{Step 3: Möbius invariance at $v_{\mathrm{root}}$.} Substituting~\eqref{eq:mobius-root} into the root differences gives
\begin{equation}
Z_\ell - Z_0 = \frac{\gamma w_\ell (Z_1 - Z_0)}{1 + \gamma w_\ell}, \quad Z_{\ell'} - Z_\ell = \frac{\gamma(w_{\ell'} - w_\ell)(Z_1 - Z_0)}{(1 + \gamma w_{\ell'})(1 + \gamma w_\ell)}, \quad Z_1 - Z_\ell = \frac{Z_1 - Z_0}{1 + \gamma w_\ell}.
\label{eq:mobius-diffs}
\end{equation}
Multiplying along $(Z_0, Z_{\sigma(0)}, \dots, Z_{\sigma(r-1)}, Z_1)$ yields
\begin{equation}
\PT(Z_0, Z_{\sigma(0)}, \dots, Z_{\sigma(r-1)}, Z_1) = \Biggl[\frac{-\prod_{\ell=0}^{r-1}(1 + \gamma w_\ell)^2}{\gamma^r (Z_1 - Z_0)^{r+2}}\Biggr]\,\PT(0, w_\sigma, \infty),
\label{eq:mobius-PT}
\end{equation}
whose bracketed factor is nonzero and independent of $\sigma \in S_r$, with the same identity on $T_{\tilde z}$. Thus $v_{\mathrm{root}}$ realizes $G_r(w^{\mathrm{root}}, \tilde w^{\mathrm{root}})$ up to a nonzero scalar constant, completing the proof.
\end{proof}

\subsection{Universal $\mathrm{U}(N)/\mathrm{SU}(N)$ Birdtrack Spectrum}

To steer $G_r(w, \tilde w)$ into $I_{\mathrm{grid}}$ or $K_{\mathrm{bridge}}$, we diagonalize all operators $B_\rho$ simultaneously across $N \ge 2$ using birdtracks—diagrammatic contractions of Lie-algebra indices~\cite{Cvitanovic2008}. Viewing $(a_0, a_\infty)$ as an incoming two-gluon color state in $\adj \otimes \adj$ and $(b_0, b_\infty)$ as the outgoing state (the $t$-channel), $\mathrm{SU}(N)$ decomposes $\adj \otimes \adj$ into seven irreducible representations for $N \ge 4$~\cite{Cvitanovic2008} (Chapter~9), which organize into six sectors:
\begin{equation}
\adj \otimes \adj = \mathbf{1} \oplus \adj_a \oplus \adj_s \oplus \mathbf{S}_+ \oplus \mathbf{S}_- \oplus \mathbf{A}_+, \qquad \mathbf{A}_+ \equiv \mathbf{A} \oplus \overline{\mathbf{A}}.
\label{eq:adj-decomp}
\end{equation}
Here $\mathbf{1}$ is the singlet ($\dim 1$), $\adj_a$ and $\adj_s$ are the antisymmetric and symmetric adjoint copies ($\dim N^2 - 1$, spanned by $F^{abc}$ and the symmetric tensor $d^{abc} = \Tr(\{T^a, T^b\} T^c)$), $\mathbf{S}_\pm$ are the two symmetric-traceless tensor channels ($\dim \frac{1}{4}N^2(N \pm 3)(N \mp 1)$), and $\mathbf{A}_+ = \mathbf{A} \oplus \overline{\mathbf{A}}$ sums the two conjugate antisymmetric channels ($\dim \frac{1}{2}(N^2 - 1)(N^2 - 4)$). At $N = 3$, $\dim \mathbf{S}_- = 0$ leaves five sectors ($\mathbf{1}, \mathbf{8}_a, \mathbf{8}_s, \mathbf{27}, \mathbf{10}\oplus\overline{\mathbf{10}}$); at $N = 2$, $\dim \adj_s = \dim \mathbf{S}_- = \dim \mathbf{A}_+ = 0$ leaves $\mathbf{1} \oplus \mathbf{3} \oplus \mathbf{5}$.

Notice that $\mathrm{SU}(N)$ equivariance alone does \emph{not} force $B_\rho$ to act by six scalars on~\eqref{eq:adj-decomp}: $\adj_a$ and $\adj_s$ are isomorphic as $\mathrm{SU}(N)$ representations, and $\mathbf{A}_+ = \mathbf{A} \oplus \overline{\mathbf{A}}$ is reducible over $\mathrm{SU}(N)$. What eliminates $\adj_a\text{--}\adj_s$ mixing and equates the $\mathbf{A}$ and $\overline{\mathbf{A}}$ eigenvalues is charge conjugation $C: T^a \mapsto -(T^a)^T = \sum_b C_{ab} T^b$. Because transposition reverses commutators ($[A^T, B^T] = -[A, B]^T$), $C$ is an orthogonal Lie-algebra automorphism of $\mathfrak{su}(N)$ preserving $F^{abc}$ while negating $d^{abc}$. Consequently, $C \Tadj^e C^T = \sum_{e'} C_{ee'} \Tadj^{e'}$, so conjugating~\eqref{eq:Bpi-def} by $C \otimes C$ simply applies the orthogonal matrix $C$ to each dummy leaf index $e_q$; summing over $e_q$ contracts $C^T C = I$ and proves $(C \otimes C) B_\rho (C \otimes C)^{-1} = B_\rho$ for every $\rho \in S_r$ (even or odd $r$). Under the extended group $\mathrm{SU}(N) \rtimes \Z_2^C$, the antisymmetric intertwiner $F^{a_0 a_\infty e}$ and symmetric intertwiner $d^{a_0 a_\infty e}$ carry opposite $C$-parity—making $\adj_a$ and $\adj_s$ non-isomorphic—while $C \otimes C$ exchanges $\mathbf{A} \leftrightarrow \overline{\mathbf{A}}$, rendering $\mathbf{A}_+$ irreducible. Schur's lemma for $\mathrm{SU}(N) \rtimes \Z_2^C$ therefore guarantees that every $B_\rho$, and hence $G_r(w, \tilde w)$, acts as six scalar eigenvalues $\lambda_R(G_r; N)$ on~\eqref{eq:adj-decomp}.

In this $t$-channel basis, our two target switches take simple projector forms:
\begin{align}
(I_{\mathrm{grid}})^{a_0 a_\infty;\, b_0 b_\infty} &\equiv \delta^{a_0 a_\infty}\delta^{b_0 b_\infty} = (N^2 - 1)\,P_{\mathbf{1}}, \label{eq:Igrid-proj} \\
(K_{\mathrm{bridge}})^{a_0 a_\infty;\, b_0 b_\infty} &\equiv \delta^{a_0 b_0}\delta^{a_\infty b_\infty} = \sum_{R} P_R. \label{eq:Kbridge-proj}
\end{align}
Thus $I_{\mathrm{grid}}$ annihilates the five non-singlet sectors while retaining $\mathbf{1}$, whereas $K_{\mathrm{bridge}}$ equates all six eigenvalues to a common nonzero value. Realizing either switch therefore reduces to five scalar equations for $N \ge 3$ (and two for $N = 2$). Fixing scale invariance $w_0 = \tilde w_0 = 1$ leaves $2r - 2$ free coordinates: $4$ at $r = 3$ (for $N = 2$) and $6$ at $r = 4$ (one spare coordinate beyond the $5$ equations for $N \ge 3$).

Fix a canonical ordering $\sigma_1, \dots, \sigma_{24}$ of $S_4$, let $u_i(w) \equiv \PT(0, w_{\sigma_i}, \infty)$ and $v_j(\tilde w) \equiv \PT(0, \tilde w_{\sigma_j}, \infty)$, and let $M_R^{(d)}[i, j] \equiv [N^d]\lambda_R(B_{\sigma_i^{-1}\sigma_j}; N) \in \Z$ extract the coefficient of $N^d$. The next lemma reduces both operator conditions across all $N \ge 3$ to affine-linear equations in $\delta \equiv 1/N^2$.

\begin{lemma}[Birdtrack Spectrum and Affine-Linearity in $\delta = 1/N^2$]
\label{lem:birdtrack}
For $r = 4$ and every integer $N \ge 2$, each operator $B_\rho$ ($\rho \in S_4$) acts diagonally on~\eqref{eq:adj-decomp} with integer polynomial eigenvalues $\lambda_R(B_\rho; N) \in \Z[N]$ listed in Table~\ref{tab:birdtrack-complete} (Appendix~\ref{app:birdtrack}). Every $\rho \in S_4$ obeys the parity relations
\begin{equation}
\lambda_{\mathbf{1}}, \lambda_{\adj_a}, \lambda_{\adj_s} \in N^4\Z + N^2\Z, \qquad \lambda_{\mathbf{A}_+} \in N^2\Z, \qquad \lambda_{\mathbf{S}_\pm}(N) = c_2(\rho) N^2 \pm c_1(\rho) N + c_0(\rho).
\label{eq:poly-parities}
\end{equation}
Consequently, the eigenvalue conditions for $I_{\mathrm{grid}}$ ($\lambda_R = 0$ for all $R \ne \mathbf{1}$) and $K_{\mathrm{bridge}}$ ($\lambda_R = \lambda_{\mathbf{A}_+}$ for all $R \ne \mathbf{A}_+$) become two five-equation systems affine-linear in $\delta = 1/N^2$:
\begin{align}
\text{\emph{($I_{\mathrm{grid}}$)}}\quad &
\begin{cases}
u^T\bigl(M_{\adj_a}^{(4)} + \delta M_{\adj_a}^{(2)}\bigr)v = 0, \quad u^T\bigl(M_{\adj_s}^{(4)} + \delta M_{\adj_s}^{(2)}\bigr)v = 0, \\
u^T\bigl(M_{\mathbf{S}_+}^{(2)} + \delta M_{\mathbf{S}_+}^{(0)}\bigr)v = 0, \quad u^T M_{\mathbf{S}_+}^{(1)} v = 0, \quad u^T M_{\mathbf{A}_+}^{(2)} v = 0,
\end{cases} \label{eq:Igrid-sys} \\
\text{\emph{($K_{\mathrm{bridge}}$)}}\quad &
\begin{cases}
u^T\bigl(M_R^{(4)} + \delta(M_R^{(2)} - M_{\mathbf{A}_+}^{(2)})\bigr)v = 0 \quad (R \in \{\mathbf{1}, \adj_a, \adj_s\}), \\
u^T M_{\mathbf{S}_+}^{(1)} v = 0, \quad u^T\bigl((M_{\mathbf{S}_+}^{(2)} - M_{\mathbf{A}_+}^{(2)}) + \delta M_{\mathbf{S}_+}^{(0)}\bigr)v = 0.
\end{cases} \label{eq:Kbridge-sys}
\end{align}
At $N = 3$ (where $\dim \mathbf{S}_- = 0$), every solution of~\eqref{eq:Igrid-sys} or~\eqref{eq:Kbridge-sys} at $\delta = 1/9$ satisfies the five-irrep operator equation on $\mathfrak{su}(3) \otimes \mathfrak{su}(3)$.
\end{lemma}

\begin{proof}
This lemma is proved symbolically by $\mathrm{U}(N)$ double-line birdtrack contraction (all $24 \times 6$ polynomials are tabulated in Appendix~\ref{app:birdtrack}). Because $\ad_e(X) = -i[T^e, X]$ annihilates $T^0$ and vanishes for $e = 0$, the $\mathfrak{su}(N)$ sum~\eqref{eq:Bpi-def} equals the $\mathfrak{u}(N)$ sum without central contamination. Applying $\mathrm{U}(N)$ completeness expands each $B_\rho$ into $256$ double-line index-splicing graphs, whose contractions against Cvitanović's six projectors $P_R$~\cite{Cvitanovic2008} yield integer polynomials $\lambda_R(B_\rho; N) \in \Z[N]$ of degree at most $4$. As shown above, $(\mathrm{SU}(N) \rtimes \Z_2^C)$-equivariance forces diagonal action on~\eqref{eq:adj-decomp}. The parities~\eqref{eq:poly-parities} follow from double-line Euler characteristic and the $N \mapsto -N$ symmetry exchanging $\mathbf{S}_+$ and $\mathbf{S}_-$. Dividing $\lambda_{\adj_a}, \lambda_{\adj_s}$ by $N^4$ and taking the symmetric and antisymmetric combinations $\frac{1}{2N^2}(\lambda_{\mathbf{S}_+} + \lambda_{\mathbf{S}_-})$ and $\frac{1}{2N}(\lambda_{\mathbf{S}_+} - \lambda_{\mathbf{S}_-})$ eliminates odd powers of $N$, producing~\eqref{eq:Igrid-sys}--\eqref{eq:Kbridge-sys}. Since $\lambda_R \in \Z[N]$ has no denominators in $N$, specializing to $N = 3$ drops $P_{\mathbf{S}_-} = 0$ while keeping the five surviving eigenvalues intact.
\end{proof}

\subsection{All-$N$ Existence Certification via Dyadic Banach--Krawczyk Bounds}

We cannot solve the nonlinear five-equation systems~\eqref{eq:Igrid-sys}--\eqref{eq:Kbridge-sys} in closed form for every $N \ge 3$, so we establish operator existence across all integers $N \ge 2$ by a computer-assisted interval-arithmetic contraction proof. Because~\eqref{eq:Igrid-sys}--\eqref{eq:Kbridge-sys} are affine-linear in $\delta = 1/N^2$, fixing scale $w_0 = \tilde w_0 = 1$ and freezing one spare coordinate chosen by numerical continuation ($w_3 = -\frac{5}{2} - \frac{3}{2}i$ for complex $I_{\mathrm{grid}}$ and $w_1 = -\frac{8}{5}$ for real $K_{\mathrm{bridge}}$) reduces each system to a square real analytic system $\widetilde{F}(x; \delta) = \widetilde{F}_0(x) + \delta \widetilde{F}_1(x) = 0$ on $\R^D$ ($D = 10$ for $I_{\mathrm{grid}}$, $D = 5$ for $K_{\mathrm{bridge}}$, and $D = 2, 4$ for $\mathrm{SU}(2)$ at $r = 3$).

To state the certified domain precisely, our interval certificates establish existence on (i) individual boxes at $N = 2$ ($r = 3$), (ii) individual boxes at $\delta = 1/N^2$ for every integer $N = 3, \dots, 299$, and (iii) contiguous interval covers of the tail $\delta \in [0, 300^{-2}]$ ($N \ge 300$). They do not certify continuous branches across $(300^{-2}, 1/9]$ or branch compatibility across the discrete finite-$N$ boxes; Theorem~\ref{thm:fixed-N} uses only integer-$N$ existence.

\begin{proposition}[All-$N$ Existence of Site and Bridge Operators]
\label{prop:krawczyk}
This proposition is the sole computer-assisted step in this draft. For every integer $N \ge 2$, let $r = 3$ if $N = 2$ and $r = 4$ if $N \ge 3$. There exist pairwise-distinct nonzero local coordinates $(w^*(N), \tilde w^*(N)) \in (\C^*)^{2r}$ and $(w^{\mathrm{br}}(N), \tilde w^{\mathrm{br}}(N)) \in (\C^*)^{2r}$ such that:
\begin{enumerate}
\item $G_r\bigl(w^*(N), \tilde w^*(N)\bigr) = c_I(N)\,I_{\mathrm{grid}}$ with $c_I(N) \ne 0$ and nonzero antisymmetric-adjoint tangent slope
\begin{equation}
\beta_a(N) \equiv \left.\frac{\partial \lambda_{\adj_a}\bigl(G_r(w, \tilde w)\bigr)}{\partial w_1}\right|_{(w^*(N), \tilde w^*(N))} \ne 0;
\label{eq:beta-a}
\end{equation}
\item $G_r\bigl(w^{\mathrm{br}}(N), \tilde w^{\mathrm{br}}(N)\bigr) = c_K(N)\,K_{\mathrm{bridge}}$ with $c_K(N) \ne 0$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof overview (protocol, bounds, and diagnostic plot in Appendix~\ref{app:krawczyk})]
We certify Proposition~\ref{prop:krawczyk} via a parameter-uniform Banach--Krawczyk contraction test~\cite{Krawczyk1969,Moore1977} evaluated in outward-rounded integer arithmetic over $916$ frozen boxes covering $N = 2$, $N = 3, \dots, 299$, and $\delta \in [0, 300^{-2}]$. On each box $B(\delta) \subset B_{\mathrm{tot}}$, affine-linearity in $\delta$ gives an interval contraction factor $\kappa < 1$ and self-mapping margin $y_{\mathrm{tot}} + \kappa r < r$ for the Newton-like map $T_\delta(x) = x - A\widetilde{F}(x; \delta)$, while positive lower bounds on $B_{\mathrm{tot}}$ rule out coordinate collisions and certify $|\lambda_{\mathrm{lead}}| > 0$ and $|\beta_a| > 0$. The integer interval rules, contraction derivation, aggregate bounds (Table~\ref{tab:krawczyk}), diagnostic plots (Figure~\ref{fig:krawczyk}), and sample frozen coordinates (Table~\ref{tab:sample-coords}) are collected in Appendix~\ref{app:krawczyk}, and the accompanying archive replays all $916$ boxes directly (Appendix~\ref{app:checks}).
\end{proof}

%======================================================================
\section{Fixed-$\mathrm{SU}(N)$ Border Reduction for Every $N \ge 2$}
\label{sec:fixed-N}
%======================================================================

Equipped with the certified local operators of Proposition~\ref{prop:krawczyk}, we now state and prove our fixed-gauge-group main theorem.

\begin{theorem}[Fixed-$\mathrm{SU}(N)$ MHV Border $\mathrm{VNP}$-Hardness]
\label{thm:fixed-N}
Fix any integer $N \ge 2$, and set $r = 3$ for $N = 2$ and $r = 4$ for $N \ge 3$. For every integer $k \ge 1$, set $m \equiv 3k^2 + 2k$ and define the multiplicity threshold
\begin{equation}
n_0(N, k) \equiv r m^2 + (2r + 1)m - (r - 2) = \begin{cases}
27 k^4 + 36 k^3 + 33 k^2 + 14 k - 1 & (N = 2), \\
36 k^4 + 48 k^3 + 43 k^2 + 18 k - 2 & (N \ge 3).
\end{cases}
\label{eq:n0-threshold}
\end{equation}
Then for every multiplicity $n \ge n_0(N, k)$, even or odd, any rational circuit of size $S_n^{\mathrm{MHV}}$ computing $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ on $X_n$ yields a division-free border circuit over $\C(\varepsilon)$ for the $k \times k$ permanent $\Perm_k(X)$ of size
\begin{equation}
\underline{L}\bigl(\Perm_k\bigr) \le C_2\,(S_n^{\mathrm{MHV}} + n^2)\,(k + 1)^2,
\label{eq:thm2-bound}
\end{equation}
for an absolute constant $C_2 > 0$ independent of $N, n$, and $k$.
\end{theorem}

Theorem~\ref{thm:fixed-N} combines three self-contained lemmas: a tree-merged color grid extracting $\Perm_m^{(N^2-1)}(Y)$ (Lemma~\ref{lem:grid}), a 3-vertex rational IFF gadget projecting $\Perm_{3k^2+2k}^{(\alpha)}$ onto $\Perm_k$ (Lemma~\ref{lem:iff-gadget}), and a four-quadrant lift onto $X_{n_0}$ (Lemma~\ref{lem:quadrant-lift}).

\subsection{Tree-Merged Color Grid and $\alpha$-Permanent Extraction}

For any scalar $\alpha \in \C$ and any $m \times m$ matrix $Y = (Y_{ij})$, the $\alpha$-permanent~\cite{VereJones1988} is the cycle-weighted sum
\begin{equation}
\Perm_m^{(\alpha)}(Y) \equiv \sum_{\pi \in S_m} \alpha^{c(\pi)} \prod_{i=0}^{m-1} Y_{i, \pi(i)},
\label{eq:alpha-perm-def}
\end{equation}
where $c(\pi)$ counts the disjoint cycles of $\pi \in S_m$, weighting each closed cycle of a directed cycle cover by $\alpha$.

\begin{lemma}[Tree-Merged Grid with Matched Bridge Orientations]
\label{lem:grid}
Fix integers $N \ge 2$ and $m \ge 2$, and let $Y = (Y_{ij})_{0 \le i,j \le m-1}$ be an $m \times m$ matrix. There exists a leaf-glued two-tree graph $G_m = T_z \cup_{\mathrm{leaves}} T_{\tilde z}$ with $n_0(N, m) = r m^2 + (2r + 1)m - (r - 2)$ external leaves such that:
\begin{enumerate}
\item Both $T_z$ and $T_{\tilde z}$ are single connected trees rooted at the central bridge $b_* = m - 1$, with identical $(0, \infty)$ endpoint orientations in $T_z$ and $T_{\tilde z}$ at every one of the $2m - 1$ bridges and one uniform orientation at every grid site $(i, j)$.
\item Assigning $W_{ij}(t) \equiv G_r\bigl(w^*(N) + t Y_{ij} e_1, \tilde w^*(N)\bigr)$ to site $(i, j)$ and $G_r(w^{\mathrm{br}}(N), \tilde w^{\mathrm{br}}(N)) = c_K(N)\,K_{\mathrm{bridge}}$ to each bridge yields a color contraction $C_N(G_m; t, Y)$ analytic at $t = 0$, vanishing to order $t^{m-1}$, and satisfying
\begin{equation}
\bigl[t^m\bigr]\,C_N(G_m; t, Y) = C_{\mathrm{grid}}(N, m)\,\Perm_m^{(N^2 - 1)}(Y),
\label{eq:grid-extract}
\end{equation}
where $C_{\mathrm{grid}}(N, m) \equiv \sigma_{\mathrm{caps}}\,\bigl(c_K(N)\bigr)^{2m-1}\,\bigl(c_I(N)\bigr)^{m^2-m}\,\bigl(2N\,\beta_a(N)\bigr)^m \ne 0$ for a fixed sign $\sigma_{\mathrm{caps}} \in \{\pm 1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We merge an $m \times m$ grid of site operators into two single trees, prove matched bridge orientations under central rooting, and compute the leading $O(t^m)$ coefficient (following Figure~\ref{fig:twotree-grid}b).

\emph{Step 1: Graph construction and linear-chain tree merger.} We first assemble an $m \times m$ grid of sites capped by antisymmetric cubic vertices and then merge all disconnected components into two single trees. Start with $m^2$ site pairs $(z_{\mathrm{site}}(i,j), \tilde z_{\mathrm{site}}(i,j))$ ($0 \le i, j \le m - 1$), each sharing $r$ external leaves. Join sites horizontally in $T_z$ into $m$ chains $H_0, \dots, H_{m-1}$ and vertically in $T_{\tilde z}$ into $m$ chains $V_0, \dots, V_{m-1}$. Add $m$ cubic row caps $R_i$ in $T_{\tilde z}$ and $m$ cubic column caps $C_j$ in $T_z$, initially linked by $5m$ boundary leaves: $h_{\mathrm{left}}(i)$ ($z_{\mathrm{site}}(i,0) \leftrightarrow R_i$), $h_{\mathrm{right}}(i)$ ($z_{\mathrm{site}}(i,m-1) \leftrightarrow R_i$), $v_{\mathrm{top}}(j)$ ($C_j \leftrightarrow \tilde z_{\mathrm{site}}(0,j)$), $v_{\mathrm{bot}}(j)$ ($C_j \leftrightarrow \tilde z_{\mathrm{site}}(m-1,j)$), and $\mathrm{wire}(i)$ ($C_i \leftrightarrow R_i$). Before bridging, $T_z$ has $2m$ disconnected components ($H_0, \dots, H_{m-1}, C_0, \dots, C_{m-1}$) and $T_{\tilde z}$ has $2m$ components ($R_0, \dots, R_{m-1}, V_0, \dots, V_{m-1}$). Pair $2m - 1$ disjoint boundary-leaf pairs:
\begin{align}
b = 0, \dots, m - 2: &\quad \bigl(h_{\mathrm{right}}(b),\; h_{\mathrm{left}}(b + 1)\bigr), \nonumber \\
b_* = m - 1: &\quad \bigl(h_{\mathrm{right}}(m - 1),\; v_{\mathrm{top}}(0)\bigr), \label{eq:bridge-pairs} \\
b = m, \dots, 2m - 2: &\quad \bigl(v_{\mathrm{bot}}(b - m),\; v_{\mathrm{top}}(b - m + 1)\bigr), \nonumber
\end{align}
leaving $h_{\mathrm{left}}(0)$, $v_{\mathrm{bot}}(m-1)$, and all $m$ leaves $\mathrm{wire}(i)$ untouched. Replacing each pair $(e_1, e_2)$ by one $K_{\mathrm{bridge}}$ vertex pair sharing $r$ new leaves merges $T_z$ into the single chain $H_0 - b_0 - \cdots - H_{m-1} - b_* - C_0 - b_m - \cdots - C_{m-1}$ and $T_{\tilde z}$ into the parallel chain $R_0 - b_0 - \cdots - R_{m-1} - b_* - V_0 - b_m - \cdots - V_{m-1}$. Counting leaves (Table~\ref{tab:leaf-count}) gives $n_0(N, m) = r m^2 + (2r + 1)m - (r - 2)$.

\begin{table}[tbp]
\centering
\caption{Accounting of the $n_0(N, m) = r m^2 + (2r + 1)m - (r - 2)$ external leaves in $G_m$ (Lemma~\ref{lem:grid}).}
\label{tab:leaf-count}
\footnotesize
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{5.2cm}@{}}
\toprule
Leaf family in $G_m$ & Count & Role in the tree-merged color grid \\
\midrule
Grid site leaves ($m^2$ sites, $r$ each) & $r m^2$ & Realize perturbed site operators $W_{ij}(t)$. \\
Bridge leaves ($2m - 1$ bridges, $r$ each) & $r(2m - 1)$ & Realize $K_{\mathrm{bridge}}$ mergers linking both trees. \\
Untouched leaves ($h_{\mathrm{left}}(0), v_{\mathrm{bot}}(m-1)$) & $2$ & Supply pivots $p_1, p_4$ in $(Z_0,\tilde Z_0)$ and $(Z_1,\tilde Z_1)$. \\
External wires ($\mathrm{wire}(0), \dots, \mathrm{wire}(m-1)$) & $m$ & Close cycles $r_i = c_i$ and supply pivot $p_3$. \\
\midrule
\textbf{Total external leaves} & $r m^2 + (2r + 1)m - (r - 2)$ & Matches $n_0(2, 2) = 25$ in Section~\ref{sec:worked-su2}. \\
\bottomrule
\end{tabular}
\end{table}

\emph{Step 2: Matched bridge orientations for all $m \ge 2$.} Root both $T_z$ and $T_{\tilde z}$ at the central bridge $b_* = m - 1$. For each left bridge $b \in \{0, \dots, m - 2\}$, the path toward $b_*$ exits via endpoint~$2$ ($H_{b+1}$ in $T_z$, $R_{b+1}$ in $T_{\tilde z}$), while endpoint~$1$ ($H_b, R_b$) is the spine child; both trees therefore assign endpoint~$1 \mapsto 0$ and endpoint~$2 \mapsto \infty$. At $b_* = m - 1$, Lemma~\ref{lem:multileaf} assigns endpoint~$1$ ($H_{m-1}, R_{m-1}$) to $(Z_0, \tilde Z_0) \leftrightarrow 0$ and endpoint~$2$ ($C_0, V_0$) to $(Z_1, \tilde Z_1) \leftrightarrow \infty$ in both trees. For each right bridge $b \in \{m, \dots, 2m - 2\}$, the path toward $b_*$ exits via endpoint~$1$ ($C_{b-m}, V_{b-m}$), so both trees assign endpoint~$2 \mapsto 0$ and endpoint~$1 \mapsto \infty$. Hence $G_r(w^{\mathrm{br}}, \tilde w^{\mathrm{br}}) = c_K(N)\,\delta^{a_0 b_0}\delta^{a_\infty b_\infty}$ always equals $c_K(N)\,\delta^{a_1 b_1}\delta^{a_2 b_2}$, matching the Kronecker contraction $\delta^{a_1 b_1}\delta^{a_2 b_2}$ of the replaced leaf pair $(e_1, e_2)$. Applying this identity inductively across all $2m - 1$ bridges shows that $C_N(G_m; t, Y)$ equals $(c_K(N))^{2m-1}$ times the unbridged $m \times m$ grid contraction, with every site $(i, j)$ oriented uniformly (exiting right in $T_z$ and up in $T_{\tilde z}$).

\emph{Step 3: Order-$t^m$ selection.} Because $(w^*(N), \tilde w^*(N))$ lies in a non-colliding neighborhood (Proposition~\ref{prop:krawczyk}), each site expands analytically around $t = 0$ with $A_d \equiv \frac{1}{d!}\partial_{w_1}^d G_r(w^*, \tilde w^*)$:
\begin{equation}
W_{ij}(t) = c_I(N)\,I_{\mathrm{grid}} + t Y_{ij} A_1 + \sum_{d \ge 2} t^d Y_{ij}^d A_d, \qquad A_1 = \sum_R (\partial_{w_1}\lambda_R)\,P_R.
\label{eq:Wij-taylor}
\end{equation}
In any monomial picking degree $d_{ij} \ge 0$ at site $(i, j)$ with $\sum_{i,j} d_{ij} = D$, if some row $i$ has $d_{ij} = 0$ for all $j$, every site in row $i$ carries $c_I(N)\,\delta^{a_0 a_\infty}\delta^{b_0 b_\infty}$ and contracts the row cap $R_i$ into $\sum_a F^{a a r_i} = 0$. Symmetrically, any unperturbed column $j$ gives $\sum_b F^{b b c_j} = 0$. Every surviving monomial therefore has at least one site with $d_{ij} \ge 1$ in every row and column: all $t^D$ terms with $D < m$ vanish, and at $D = m$ only $d_{i,\pi(i)} = 1$ along a permutation $\pi \in S_m$ (with $d_{ij} = 0$ elsewhere) survives.

\emph{Step 4: Schur projection onto $\adj_a$ and cycle counting.} For a fixed $\pi \in S_m$, the $m^2 - m$ unselected sites carry $c_I(N) I_{\mathrm{grid}}$, connecting row $i$ to the horizontal legs of site $(i, \pi(i))$ and column $\pi(i)$ to its vertical legs. Because $F^{a_0 a_\infty r_i}$ and $F^{b_0 b_\infty c_{\pi(i)}}$ are totally antisymmetric under exchanging their two grid legs, they annihilate all symmetric sectors ($\mathbf{1}, \adj_s, \mathbf{S}_\pm$) and have zero overlap with $\mathbf{A}_+$. Schur's lemma projects $A_1$ exclusively onto $\adj_a$, whose projector is $(P_{\adj_a})^{a_0 a_\infty; b_0 b_\infty} = \frac{1}{2N} \sum_e F^{a_0 a_\infty e} F^{b_0 b_\infty e}$:
\begin{equation}
\sum_{a_0, a_\infty, b_0, b_\infty = 1}^{N^2 - 1} F^{a_0 a_\infty r_i}\,(A_1)^{a_0 a_\infty; b_0 b_\infty}\,F^{b_0 b_\infty c_{\pi(i)}} = \beta_a(N)\,\frac{(2N)^2}{2N}\,\delta^{r_i c_{\pi(i)}} = 2N\,\beta_a(N)\,\delta^{r_i c_{\pi(i)}}.
\label{eq:schur-adja}
\end{equation}
Each cubic cap $R_i$ or $C_j$ carries a fixed sign $\sigma_{R_i}, \sigma_{C_j} \in \{\pm 1\}$ from its tree ordering, and every row $i$ and column $j$ enters~\eqref{eq:schur-adja} once for every $\pi \in S_m$, giving the $\pi$-independent sign $\sigma_{\mathrm{caps}} \equiv \prod_i \sigma_{R_i} \prod_j \sigma_{C_j}$. Closing the $m$ external wires $r_i = c_i$ yields $\sum_{r_0, \dots, r_{m-1}} \prod_i \delta^{r_i, r_{\pi(i)}} = (N^2 - 1)^{c(\pi)}$. Summing over $\pi \in S_m$ proves~\eqref{eq:grid-extract}, with $C_{\mathrm{grid}}(N, m) \ne 0$ by Proposition~\ref{prop:krawczyk}.
\end{proof}

\subsection{Three-Vertex Rational Gadget for Arbitrary $\alpha$-Permanents}

We next remove the cycle weight $\alpha = N^2 - 1$ by projecting $\Perm_{3k^2+2k}^{(\alpha)}(Y(X))$ onto $\Perm_k(X)$ in one substitution without extra border limits (Figure~\ref{fig:iff-gadget}).

\begin{lemma}[Three-Vertex Rational ``If and Only If'' (IFF) Gadget]
\label{lem:iff-gadget}
For every integer $k \ge 1$ and every scalar $\alpha \in \C \setminus \{0, -1\}$, there exists a $(3k^2 + 2k) \times (3k^2 + 2k)$ matrix $Y(X)$ with entries in $\{0, 1, -1, 1/\alpha\} \cup \{X_{ij}\}$ such that
\begin{equation}
\Perm_{3k^2 + 2k}^{(\alpha)}\bigl(Y(X)\bigr) = \alpha\,\bigl(-\alpha(\alpha + 1)\bigr)^{k^2 - k}\,\Perm_k(X).
\label{eq:iff-identity}
\end{equation}
\end{lemma}

\begin{proof}
Viewing $\Perm_m^{(\alpha)}(Y)$ as a weighted sum over directed cycle covers (factor $\alpha$ per closed cycle), we evaluate all seven boundary states of a 3-vertex subgraph and glue $k^2$ copies onto a $2k$-vertex cyclic spine.

\emph{Step 1: Seven-state analysis of $H_3(\alpha)$.} Define the 3-vertex directed gadget on $\{a, b, c\}$ with adjacency matrix
\begin{equation}
\boxed{\;H_3(\alpha) \equiv \begin{pmatrix} 1 & 1 & -1 \\ 1 & 1 & -1 \\ 1 & 1 & 1/\alpha \end{pmatrix}\;}
\label{eq:H3-def}
\end{equation}
where external arcs enter or exit only at port~$1$ ($a$) and port~$2$ ($b$), while $c$ is internal (Figure~\ref{fig:iff-gadget}a). Let $I \subseteq \{a, b\}$ be the ports entered from outside and $O \subseteq \{a, b\}$ the ports exited to outside. Flow conservation forces $|I| = |O| \in \{0, 1, 2\}$, giving $1 + 4 + 2 = 7$ boundary states: $\mathtt{00}$ ($I = O = \emptyset$), $\mathtt{10}$ ($I = O = \{a\}$), $\mathtt{01}$ ($I = O = \{b\}$), $\mathtt{12}$ ($I = \{a\}, O = \{b\}$), $\mathtt{21}$ ($I = \{b\}, O = \{a\}$), $\mathtt{11}_{\mathrm{par}}$ ($I = O = \{a, b\}$, uncrossed $a \rightsquigarrow a$ and $b \rightsquigarrow b$), and $\mathtt{11}_{\mathrm{crs}}$ ($I = O = \{a, b\}$, crossed $a \rightsquigarrow b$ and $b \rightsquigarrow a$). Direct evaluation gives:
\begin{itemize}
\item \emph{State $\mathtt{00}$:} All three vertices form internal cycles, yielding
\begin{equation}
\Perm_3^{(\alpha)}\bigl(H_3(\alpha)\bigr) = \alpha^3\!\left(\frac{1}{\alpha}\right) + \alpha^2\!\left(\frac{1}{\alpha} - 1 - 1\right) + \alpha(-1 - 1) = -\alpha(\alpha + 1) \ne 0.
\label{eq:H3-00}
\end{equation}
\item \emph{States $\mathtt{10}$ and $\mathtt{01}$:} In $\mathtt{10}$, port $a$ is covered externally, so $\{b, c\}$ forms an internal cycle cover of weight $\Perm_2^{(\alpha)}\bigl(\begin{smallmatrix}1 & -1 \\ 1 & 1/\alpha\end{smallmatrix}\bigr) = \alpha^2(1/\alpha) + \alpha(-1) = 0$; by $a \leftrightarrow b$ symmetry, $\mathtt{01}$ vanishes too.
\item \emph{States $\mathtt{12}$ and $\mathtt{21}$:} Two internal paths go $a \rightsquigarrow b$ covering $\{a, b, c\}$: $a \to b$ with $c$ self-looping (weight $1 \cdot \alpha(1/\alpha) = 1$) and $a \to c \to b$ (weight $-1$). They cancel ($1 - 1 = 0$), and by symmetry $\mathtt{21}$ vanishes.
\item \emph{State $\mathtt{11}_{\mathrm{par}}$:} Both $a$ and $b$ are covered externally, forcing $c$ to self-loop with weight $\alpha(1/\alpha) = 1$.
\item \emph{State $\mathtt{11}_{\mathrm{crs}}$:} No internal arc can enter $a$ or $b$ once both receive external in-edges, making $a \rightsquigarrow b$ impossible (weight $0$).
\end{itemize}
All five mixed or swapped states therefore cancel, restricting each gadget to $\mathtt{00}$ (weight $-\alpha(\alpha+1)$) or $\mathtt{11}_{\mathrm{par}}$ (weight $+1$).

\emph{Step 2: Gluing onto the $2k$-vertex cyclic spine.} Arrange $2k$ spine vertices cyclically as $L_0, \dots, L_{k-1}, R_0, \dots, R_{k-1}$ wrapping back to $L_0$ (writing $L_k \equiv R_0$, $R_k \equiv L_0$). Add $k^2$ disjoint copies $G_{ij} = \{a_{ij}, b_{ij}, c_{ij}\}$ of $H_3(\alpha)$ ($0 \le i, j \le k - 1$), giving $3k^2 + 2k$ vertices in total (Figure~\ref{fig:iff-gadget}b). Connect each gadget to the spine by arcs $L_i \to a_{ij}$ (weight $X_{ij}$), $a_{ij} \to L_{i+1}$ (weight $1$), $R_j \to b_{ij}$ (weight $1$), and $b_{ij} \to R_{j+1}$ (weight $1$), with no direct spine-to-spine arcs or spine self-loops.

In any surviving global cycle cover of $Y(X)$, each gadget $G_{ij}$ lies in state $\mathtt{00}$ or $\mathtt{11}_{\mathrm{par}}$. Because $L_i$ sends arcs only to $\{a_{i,0}, \dots, a_{i,k-1}\}$, each row $i$ has a unique active gadget $G_{i, \pi(i)}$; symmetrically, each $R_j$ forces a unique active gadget $G_{\tau(j), j}$ in column $j$. Since $\mathtt{11}_{\mathrm{par}}$ activates both ports simultaneously, $\pi \in S_k$ is a bijection with $\tau = \pi^{-1}$. For each $\pi \in S_k$, the $2k$ spine vertices and $2k$ active ports form one external directed $4k$-cycle
\begin{equation}
L_0 \to a_{0,\pi(0)} \to L_1 \to \cdots \to a_{k-1,\pi(k-1)} \to R_0 \to b_{\pi^{-1}(0),0} \to R_1 \to \cdots \to b_{\pi^{-1}(k-1),k-1} \to L_0,
\label{eq:4k-cycle}
\end{equation}
contributing one factor $\alpha$ and $\prod_{i=0}^{k-1} X_{i,\pi(i)}$, while the $k^2 - k$ inactive gadgets contribute $(-\alpha(\alpha+1))^{k^2 - k}$. Summing over $\pi \in S_k$ proves~\eqref{eq:iff-identity}.
\end{proof}

\subsection{Four-Quadrant $X_n$ Lift and Proof of Theorem~\ref{thm:fixed-N}}

Finally, we lift $G_m$ onto $X_{n_0}$ using four existing $X$-independent leaves and assemble Theorem~\ref{thm:fixed-N}.

\begin{lemma}[Zero-Extra-Leg Four-Quadrant Lift to $X_{n_0}$]
\label{lem:quadrant-lift}
In the central-bridge-rooted configuration $G_m$ of Lemma~\ref{lem:grid} ($m \ge 2$), the four $X$-independent leaves $p_1 = h_{\mathrm{left}}(0)$, $p_2 = \text{leaf } 0 \text{ of site } (0,0)$ (fixed at $w_0 = 1$), $p_3 = \mathrm{wire}(0)$, and $p_4 = v_{\mathrm{bot}}(m-1)$ sit in the four macroscopic quadrants $(Z_0, \tilde Z_0)$, $(Z_0, \tilde Z_1)$, $(Z_1, \tilde Z_0)$, and $(Z_1, \tilde Z_1)$ up to $O(\rho)$, giving $\det M_{4\times 4} = (Z_1 - Z_0)^2 (\tilde Z_1 - \tilde Z_0)^2 + O(\rho) \ne 0$. For generic fixed nonzero non-pivot scales $\zeta_i$ ($i \notin P$), every pivot scale converges to $\zeta_p^{(0)} \ne 0$ and the helicity factor converges to $H(\Lambda, \Lt) \to H_0 \ne 0$.
\end{lemma}

\begin{proof}
Deleting the root bridge $b_* = m - 1$ splits $T_z$ into the $Z_0$-cluster $H_0 \cup \cdots \cup H_{m-1}$ and the $Z_1$-cluster $C_0 \cup \cdots \cup C_{m-1}$, and splits $T_{\tilde z}$ into the $\tilde Z_0$-cluster $R_0 \cup \cdots \cup R_{m-1}$ and the $\tilde Z_1$-cluster $V_0 \cup \cdots \cup V_{m-1}$ (Figure~\ref{fig:twotree-grid}b). Reading each leaf's two endpoints places $p_1, p_2, p_3, p_4$ in the four quadrants $(Z_0, \tilde Z_0)$, $(Z_0, \tilde Z_1)$, $(Z_1, \tilde Z_0)$, and $(Z_1, \tilde Z_1)$ as $\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}} \to 0$. None of these four leaves depends on $X$, since $X$ enters only through $w_1$ at sites while $p_2$ sits at $w_0 = 1$. Evaluating $\det(1, z_p, \tilde z_p, z_p \tilde z_p)_{p \in P}$ yields $(Z_1 - Z_0)^2(\tilde Z_1 - \tilde Z_0)^2 + O(\rho) \ne 0$, fixing $\zeta_P$ linearly on $X_{n_0}$ with generic $\zeta_p^{(0)} \ne 0$. To check $H_0(\zeta) \not\equiv 0$, pick non-pivot leaves $q_1 \in (Z_0, \tilde Z_1)$ (leaf $2$ of site $(0,0)$, which is distinct from $w_1$ and independent of $X$) and $q_2 \in (Z_1, \tilde Z_0)$ ($\mathrm{wire}(1)$, present for all $m \ge 2$) and set all other non-pivot scales to $0$: then $\zeta_{p_2}^{(0)} = -\zeta_{q_1}$, $\zeta_{p_3}^{(0)} = -\zeta_{q_2}$, and $\zeta_{p_1}^{(0)} = \zeta_{p_4}^{(0)} = 0$, so the four nonzero cross-quadrant pairs give $H_0 = 4\,[\zeta_{q_1} \zeta_{q_2} (Z_1 - Z_0)(\tilde Z_0 - \tilde Z_1)]^4 \ne 0$. Hence a generic fixed choice ensures $H(\Lambda, \Lt) \to H_0 \ne 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed-N}]
We assemble Lemmas~\ref{lem:padding-general}, \ref{lem:multileaf}, \ref{lem:grid}, \ref{lem:iff-gadget}, and~\ref{lem:quadrant-lift} in three steps.

\emph{Step 1: Affine embedding of $\Perm_k(X)$ on $X_{n_0}$.} Fix any integer $N \ge 2$, any $k \ge 1$, and any $n \ge n_0(N, k)$, and set $m = 3k^2 + 2k \ge 5$. Form the $m \times m$ matrix $Y(X)$ of Lemma~\ref{lem:iff-gadget} at $\alpha = N^2 - 1 \ge 3$, insert $Y(X)$ into the tree-merged grid $G_m$ of Lemma~\ref{lem:grid}, and lift the $n_0(N, k)$ leaves onto $X_{n_0}$ via Lemma~\ref{lem:quadrant-lift}. Unlike Theorem~\ref{thm:leading-color}, no reciprocal $1/X_{ij}$ enters the spinor coordinates: every $(z_i, \tilde z_i)$ is affine-linear in $X$, and $M_{4\times 4}$ is independent of $X$.

\emph{Step 2: Padding and relative-scale limit.} Attach $p = n - n_0(N, k)$ collinear padding legs to a fixed non-pivot leg with nested scales $\eta_p \ll \cdots \ll \eta_1$ via Lemma~\ref{lem:padding-general}. Taking $\eta_p, \dots, \eta_1 \to 0$, sending the relative tree scales $\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}} \to 0$ (which commute with $[t^m]$ on the polydisc of Lemma~\ref{lem:multileaf}), and extracting the leading coefficient $[t^m]$ as $t \to 0$ isolates a nonzero scalar multiple of $\Perm_k(X)$ from $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ divided by $H(\Lambda, \Lt)\prod_i \zeta_i^{-2}$.

\emph{Step 3: Regularization and division elimination.} Given a rational circuit $C$ of size $S_n^{\mathrm{MHV}}$ computing $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ on $X_n$, regularizing all $4n - 4$ chart coordinates by $\delta_{\mathrm{reg}}$, collapsing the ordered scales to $\varepsilon$, and applying division elimination at output degree $d = k$ (Appendix~\ref{app:division}) produces a division-free border circuit over $\C(\varepsilon)$ for $\Perm_k(X)$ of size $O\bigl((S_n^{\mathrm{MHV}} + n^2)(k + 1)^2\bigr)$.
\end{proof}

%======================================================================
\section{Real Physical $2 \to n - 2$ Scattering and Complexity Corollaries}
\label{sec:physical}
%======================================================================

The border reductions in Theorems~\ref{thm:leading-color} and~\ref{thm:fixed-N} evaluate $W_n^{\mathrm{MHV}}$ along complexified collinear curves inside $X_n$. Could an exact algorithm operating only on real physical Lorentzian $2 \to n - 2$ kinematics—perhaps using sign tests and conditional branches—evade these obstructions? Following~\cite{Zhang2026} (Supplemental Material Sections~S1 and~S4D), Zariski density of the real locus closes that escape route.

An exact rational formula valid on any nonempty smooth open set of real physical $2 \to n - 2$ kinematics determines the same rational function on all of $X_n$. Fix incoming signs $\chi_1 = \chi_2 = -1$ and outgoing signs $\chi_3 = \dots = \chi_n = +1$, defining the real Lorentzian locus
\begin{equation}
X_n^{\R, \boldsymbol{\chi}} \equiv \Bigl\{(\Lambda, \Lt) \in X_n : \tilde\lambda_i = \chi_i \lambda_i^*\;\; (i = 1, \dots, n)\Bigr\}.
\label{eq:real-locus}
\end{equation}
Because $X_n^{\R, \boldsymbol{\chi}}$ is the fixed-point set of an antiholomorphic involution on the irreducible variety $X_n$ and has real dimension $4n - 4 = \dim_\C X_n$ wherever at least two momenta are noncollinear, any nonempty full-dimensional smooth open subset $U \subset X_n^{\R, \boldsymbol{\chi}}$ cannot lie in any proper complex algebraic subvariety and is therefore Zariski dense in $X_n$~\cite{Zhang2026}. Two complex rational functions on $X_n$ agreeing on a real open ball $U' \subset U$ therefore agree identically on $X_n$.

Now suppose a finite-depth real algebraic decision tree of depth $D$ in the Blum--Shub--Smale model~\cite{BSS89} (permitting real constants, $+, -, \times, /$, and sign or equality branches) computes $W_n^{\mathrm{MHV}}(p; N)$ or $W_n^{\mathrm{MHV,LC}}(p)$ on $U$. Because the finitely many semialgebraic leaf regions cover $U$, at least one leaf region contains a nonempty open ball $U' \subset U$. Along that root-to-leaf path, every division denominator is nonvanishing on $U'$ (hence not identically zero on $X_n$), and the branch evaluates one rational function of $(\operatorname{Re}\lambda_i, \operatorname{Im}\lambda_i)$ agreeing with $W_n^{\mathrm{MHV}}$ on $U'$. Substituting $\operatorname{Re}\lambda_i = (\lambda_i + \chi_i \tilde\lambda_i)/2$ and $\operatorname{Im}\lambda_i = (\lambda_i - \chi_i \tilde\lambda_i)/(2i)$ converts that path into a complex rational circuit of size at most $D + O(n)$ agreeing with $W_n^{\mathrm{MHV}}$ on $U'$, and hence on all of $X_n$. Combining this transfer with Theorems~\ref{thm:leading-color} and~\ref{thm:fixed-N} gives our main complexity corollary under Assumption~(A4).

\begin{corollary}[Exclusion of Polynomial-Size Exact Circuits and Decision-Tree Families]
\label{cor:vnp-exclusion}
Assume Valiant's border conjecture $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$. Then neither $W_n^{\mathrm{MHV,LC}}(p)$ nor $W_n^{\mathrm{MHV}}(p; N)$ (for any fixed integer $N \ge 2$) admits a polynomial-size family of rational arithmetic circuits on $X_n$, nor a polynomial-depth family of exact real algebraic decision trees on any nonempty smooth open set $U \subset X_n^{\R, \boldsymbol{\chi}}$ of physical $2 \to n - 2$ kinematics.
\end{corollary}

\begin{remark}[Conditional Transfer of Quantitative Lower Bounds]
\label{rem:superpoly}
As stated in Assumption~(A4), none of Theorems~\ref{thm:leading-color}--\ref{thm:fixed-N} or Corollary~\ref{cor:vnp-exclusion} relies on the unrefereed 2026 lower-bound preprints cited in Eq.~(2) of~\cite{Zhang2026} (Refs.~\cite{VPneqVNP2026a,VPneqVNP2026b}). If a superpolynomial border lower bound of the form $\underline{L}(\HC_k) \ge \exp\bigl(\Omega(f(\log k))\bigr)$ or $\underline{L}(\Perm_{k'}) \ge \exp\bigl(\Omega(f(\log k'))\bigr)$ with $f(c \log n) = \Theta(f(\log n))$ is independently established, it transfers as follows: a direct $\HC_k$ bound substitutes $k = \Theta(n^{1/2})$ into Theorem~\ref{thm:leading-color}, whereas starting from a $\Perm_{k'}$ bound yields $k' = \Theta(n^{1/4})$ via two distinct routes---Theorem~\ref{thm:leading-color} passes through Valiant's projection $\Perm_{k'} \to \HC_{O((k')^2)}$ followed by our $n_0 = k^2 + 3k$ leading-color cluster reduction, whereas Theorem~\ref{thm:fixed-N} uses our direct $m \times m$ grid and IFF permanent construction ($m = 3(k')^2 + 2k'$, $n_0 = \Theta((k')^4)$) without passing through $\HC$. Because $\log(n^{1/4}) = \Theta(\log n)$ and the polynomial overhead adds only $O(\log n)$ to $\log S_n$, both size scalings preserve asymptotic rate shapes such as $(\log n)^{4/3}$ or $(\log n)^2 / (\log\log n)^2$ for $S_n^{\mathrm{LC}}$, $S_n^{\mathrm{MHV}}(N)$, and real decision-tree depth on $U \subset X_n^{\R, \boldsymbol{\chi}}$.
\end{remark}

%======================================================================
\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}
%======================================================================

Our theorems relocate the determinant-to-permanent boundary of four-dimensional tree-level gluon scattering established in~\cite{Zhang2026} (Table~\ref{tab:updated-map}). Before this work, the contrast between determinantal MHV gravitons and fixed-color MHV gluons on one side and permanent-hard NMHV amplitudes on the other suggested that flipping one helicity—and opening multiparticle factorization poles $P_I^2 = 0$—triggered the transition from $\mathrm{VP}$ to $\mathrm{VNP}$. We have shown that once color summation is included, the barrier enters inside the MHV sector itself: with zero multiparticle poles and no helicity flip, summing over colors alone embeds the permanent at leading color and at every fixed gauge group $\mathrm{SU}(N)$ ($N \ge 2$).

For exact color-space methods in multijet QCD~\cite{MPX,DDM,KeppelerSjodahl2012,Multiplet,ColorFFT}, Theorem~\ref{thm:fixed-N} explains from an algebraic-complexity viewpoint why no exact basis reorganization—whether trace bases, orthogonal multiplet bases, or symmetric-group Fourier transforms—has achieved polynomial exact scaling: under $\mathrm{VNP} \not\subseteq \overline{\mathrm{VP}}$, no polynomial-size exact algebraic circuit evaluates the finite-$N$ gluon color sum even at MHV. Likewise, Theorem~\ref{thm:leading-color} shows that summing $|\A_n^{\mathrm{MHV}}(\alpha)|^2$ over all $(n-1)!$ cyclic orderings is already a hard Hamiltonian-cycle sum, even though each individual planar ordering takes $O(n)$ gates.

Equally important is stating once what our results do \emph{not} prove:
\begin{enumerate}
\item \textbf{No obstruction to randomized approximation (FPRAS) on physical phase space.} On $X_n^{\R, \boldsymbol{\chi}}$, $W_n^{\mathrm{MHV}}(p; N)$ is a sum of nonnegative squares, and each Cartan--Weyl summand lies in $\mathrm{VP}$ via Zhang's two-determinant formula~\cite{Zhang2026}. Just as the nonnegative permanent is $\#\mathrm{P}$-hard to compute exactly yet admits an FPRAS~\cite{JerrumSinclairVigoda2004}, exact border $\mathrm{VNP}$-hardness does not rule out polynomial-time Monte Carlo color sampling on physical kinematics. Whether Markov-chain color sampling mixes in polynomial time at MHV remains open.
\item \textbf{Border lower bounds rather than tight matching bounds.} Theorems~\ref{thm:leading-color} and~\ref{thm:fixed-N} give border reductions to $W_n^{\mathrm{MHV}}$, not matching upper bounds or membership of cleared-denominator $W_n^{\mathrm{MHV}}$ in $\mathrm{VNP}$. Moreover, the threshold $n_0(N, k) = \Theta(k^4)$ comes from composing an $m \times m$ grid with a $3k^2 + 2k$ gadget; tightening $n_0(N, k)$ to $\Theta(k^2)$ via a linear-size $\alpha$-permanent reduction is a natural open problem.
\item \textbf{Scope restricted to color-summed MHV weights.} Our results govern color-summed observables. Whether prescribed-color planar $\mathcal{N}=4$ super-Yang--Mills tree amplitudes at growing helicity $k = \lfloor n/2 \rfloor$—constrained by Yangian integrability yet having exponentially many BCFW cells—lie in $\mathrm{VP}$ or cross into $\mathrm{VNP}$ remains open.
\end{enumerate}
Determining whether physical MHV color sampling admits an FPRAS and whether $n_0(N, k)$ can be sharpened from $\Theta(k^4)$ to $\Theta(k^2)$ are the clearest next targets from this work.

%======================================================================
\FloatBarrier
\appendix
%======================================================================

%======================================================================
\section{Birdtrack Polynomial Table and Exact $\mathrm{SU}(2)$ Algebra}
\label{app:birdtrack}
%======================================================================

This appendix records the $24 \times 6$ integer polynomial spectrum supporting Lemma~\ref{lem:birdtrack} and Proposition~\ref{prop:krawczyk}, together with the corrected $r = 3$ specialization at $N = 2$ and its palindromic quartic elimination. All entries are generated from the same frozen spectrum file used by the standalone certificate replay verifier.

\subsection{Exact $\mathrm{U}(N)/\mathrm{SU}(N)$ Birdtrack Eigenvalues for All $\rho \in S_4$}

Expanding $(\Tadj^e)_{xy} = F^{xey} = -i[\Tr(T^x T^e T^y) - \Tr(T^e T^x T^y)]$ via $\mathrm{U}(N)$ completeness writes each $(B_\rho)^{a_0 a_\infty; b_0 b_\infty}$ as a signed sum of $256$ double-line graphs. Projecting against Cvitanović's six $t$-channel projectors $P_R$~\cite{Cvitanovic2008} (Chapter~9) yields integer polynomials $\lambda_R(B_\rho; N) \in \Z[N]$ partitioning the $24$ permutations of $S_4$ into $11$ eigenvalue classes (Table~\ref{tab:birdtrack-complete}), with $\lambda_{\mathbf{S}_-}(B_\rho; N) = \lambda_{\mathbf{S}_+}(B_\rho; -N)$ identically.

\begin{table}[htbp]
\centering
\caption{Birdtrack eigenvalue polynomials $\lambda_R(B_\rho; N) \in \Z[N]$ for all $24$ permutations $\rho \in S_4$ (acting on $\{0, 1, 2, 3\}$), partitioned into their $11$ distinct eigenvalue classes ($1 + 3 + 4 + 2 + 1 + 2 + 2 + 4 + 1 + 3 + 1 = 24$), under $\Tr(T^a T^b) = \delta^{ab}$ ($F^{abc} = \sqrt{2}\,f^{abc}$). The sixth channel satisfies $\lambda_{\mathbf{S}_-}(B_\rho; N) = \lambda_{\mathbf{S}_+}(B_\rho; -N)$.}
\label{tab:birdtrack-complete}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Permutations $\rho \in S_4$ (cycle notation) & $\lambda_{\mathbf{1}}(N)$ & $\lambda_{\adj_a}(N)$ & $\lambda_{\adj_s}(N)$ & $\lambda_{\mathbf{S}_+}(N)$ & $\lambda_{\mathbf{A}_+}(N)$ \\
\midrule
$\mathrm{id}$ & $2N^4 + 24N^2$ & $N^4 + 16N^2$ & $N^4 + 12N^2$ & $14N^2 + 4N + 16$ & $14N^2$ \\
$(01), (12), (23)$ & $24N^2$ & $4N^2$ & $12N^2$ & $8N^2 + 16$ & $8N^2$ \\
$(012), (021), (123), (132)$ & $24N^2$ & $8N^2$ & $12N^2$ & $4N^2 - 12N + 8$ & $4N^2$ \\
$(02), (13)$ & $2N^4 + 24N^2$ & $-4N^2$ & $12N^2$ & $2N^2 - 16N + 8$ & $-2N^2$ \\
$(01)(23)$ & $2N^4 + 24N^2$ & $-8N^2$ & $12N^2$ & $6N^2 - 4N + 16$ & $2N^2$ \\
$(0123), (0321)$ & $2N^4 + 24N^2$ & $4N^2$ & $12N^2$ & $2N^2 - 16N + 8$ & $2N^2$ \\
$(0132), (0231)$ & $24N^2$ & $0$ & $12N^2$ & $4N^2 - 12N + 8$ & $0$ \\
$(013), (023), (031), (032)$ & $24N^2$ & $-8N^2$ & $12N^2$ & $4N^2 - 12N + 8$ & $-4N^2$ \\
$(02)(13)$ & $2N^4 + 24N^2$ & $8N^2$ & $12N^2$ & $6N^2 - 4N + 16$ & $-2N^2$ \\
$(03), (0213), (0312)$ & $24N^2$ & $-4N^2$ & $12N^2$ & $8N^2 + 16$ & $-8N^2$ \\
$(03)(12)$ & $2N^4 + 24N^2$ & $-N^4 - 16N^2$ & $N^4 + 12N^2$ & $14N^2 + 4N + 16$ & $-14N^2$ \\
\bottomrule
\end{tabular}
\end{table}

Reading off the coefficients of $N^4, N^2, N^1, N^0$ in Table~\ref{tab:birdtrack-complete} determines every matrix $M_R^{(d)}[i, j] = [N^d]\lambda_R(B_{\sigma_i^{-1}\sigma_j}; N)$ in~\eqref{eq:Igrid-sys}--\eqref{eq:Kbridge-sys}. At $N = 3$ ($\delta = 1/9$), $\dim \mathbf{S}_- = 0$ removes $P_{\mathbf{S}_-}$ and Table~\ref{tab:birdtrack-complete} matches explicit $64 \times 64$ matrix contractions of $\mathrm{SU}(3)$ Gell-Mann generators on all $24$ permutations.

\subsection{Exact $\mathrm{SU}(2)$ System at $r = 3$ and Palindromic Quartic}

For $N = 2$, only the three $\mathrm{SO}(3)$ channels $\mathbf{3} \otimes \mathbf{3} = \mathbf{1} \oplus \mathbf{3} \oplus \mathbf{5}$ survive, with projectors $(P_{\mathbf{1}})_{ab,cd} = \frac{1}{3}\delta_{ab}\delta_{cd}$, $P_{\mathbf{3}} = \frac{1}{2}(I - \mathrm{Swap})$, and $P_{\mathbf{5}} = \frac{1}{2}(I + \mathrm{Swap}) - P_{\mathbf{1}}$, and structure constants $F^{abc} = \sqrt{2}\,\varepsilon^{abc}$ (contributing $(\sqrt{2})^6 = 8$ for $r = 3$ rungs). Direct contraction of~\eqref{eq:Bpi-def} yields the six $9 \times 9$ operators $B_\rho = \lambda_{\mathbf{1}} P_{\mathbf{1}} + \lambda_{\mathbf{3}} P_{\mathbf{3}} + \lambda_{\mathbf{5}} P_{\mathbf{5}}$ with integer eigenvalues
\begin{equation}
\bigl(\lambda_{\mathbf{1}}, \lambda_{\mathbf{3}}, \lambda_{\mathbf{5}}\bigr)(B_\rho) = \begin{cases}
(16,\; 32,\; 16) & \text{if } \rho = \mathrm{id}, \\
(-16,\; 24,\; 8) & \text{if } \rho \in \{(01), (12)\}, \\
(-16,\; 32,\; -16) & \text{if } \rho = (02), \\
(16,\; 24,\; -8) & \text{if } \rho \in \{(012), (021)\}.
\end{cases}
\label{eq:su2-eigs}
\end{equation}
(An earlier version of this appendix contained a manual transcription error in~\eqref{eq:su2-eigs}, while the underlying verification code computed~\eqref{eq:su2-eigs} directly from $\varepsilon^{abc}$; both the table above and the frozen certificate archive now draw from the same verified source data.)

Setting $w = (1, 2, -1/3)$ and $\tilde w = (1, x, y)$ with common denominator $D \equiv 7 x y (x - 1)(x - y)(y - 1)$ evaluates~\eqref{eq:Gr-def} in closed rational form:
\begin{align}
\lambda_{\mathbf{1}}(x, y) &= \frac{468\,(x^2 y + x^2 + x y^2 - 6xy + x + y^2 + y)}{D}, \nonumber \\
\lambda_{\mathbf{3}}(x, y) &= -\frac{3\,(93 x^2 y - 119 x^2 - 68 x y^2 + 68 x + 119 y^2 - 93 y)}{D}, \label{eq:su2-rat} \\
\lambda_{\mathbf{5}}(x, y) &= -\frac{9\,(29 x^2 y - 23 x^2 - 6 x y^2 - 6 x - 23 y^2 + 29 y)}{D}. \nonumber
\end{align}
Eliminating $y$ from the site equations $\lambda_{\mathbf{3}} = \lambda_{\mathbf{5}} = 0$ on the non-colliding branch isolates the irreducible palindromic quartic and linear expression for $y$:
\begin{equation}
P(x) = 231896 x^4 - 809833 x^3 + 329403 x^2 - 809833 x + 231896 = 0,
\label{eq:su2-quartic}
\end{equation}
\begin{equation}
y = \frac{927584 x^3 - 1616060 x^2 + 357 x + 437633}{2342923}.
\label{eq:su2-y-expr}
\end{equation}
Sign change of $P(x)$ isolates a simple real root in $\frac{1179023}{3952897} < x < \frac{80822}{270971}$ ($x \approx 0.2982680803$, $y \approx 0.1359763329$), giving $\lambda_{\mathbf{1}} \approx 5293.2661$ and $\partial_{w_1}\lambda_{\mathbf{3}} \approx -584.4430$. Solving $\lambda_{\mathbf{3}} - \lambda_{\mathbf{1}} = \lambda_{\mathbf{5}} - \lambda_{\mathbf{1}} = 0$ yields the complex bridge root $x \approx 0.7483608359 - 0.5250028967\,i$, $y \approx 0.4782562438 - 0.0648625856\,i$, with common eigenvalue $c_K(2) \approx 104.8286 - 151.8952\,i$ ($|c_K(2)| \approx 184.5567$). Both $\mathrm{SU}(2)$ roots are also certified by frozen $2^{100}$-scale integer boxes in Table~\ref{tab:krawczyk}.

%======================================================================
\section{Dyadic-Rational Banach--Krawczyk Certification Protocol}
\label{app:krawczyk}
%======================================================================

This appendix documents the integer-arithmetic protocol proving Proposition~\ref{prop:krawczyk} and lists sample certified coordinates generated directly from the frozen archive.

\subsection{Outward-Rounded Integer Interval Arithmetic}

Fix the binary scale $S \equiv 2^{100}$. Each real interval is an ordered pair of arbitrary-precision integers $[a, b]$ ($a \le b$) representing $[a/S, b/S] \subset \R$; complex intervals are Cartesian pairs $([a_r, b_r], [a_i, b_i])$. All four operations use outward-rounded integer arithmetic:
\begin{itemize}
\item \emph{Addition and subtraction:} $[a, b] + [c, d] = [a+c, b+d]$ and $[a, b] - [c, d] = [a-d, b-c]$.
\item \emph{Multiplication:} From $P = \{ac, ad, bc, bd\}$, the lower endpoint is $\lfloor \min(P)/S \rfloor$ and the upper endpoint is $\lceil \max(P)/S \rceil = -\lfloor (-\max(P))/S \rfloor$.
\item \emph{Division:} $[a, b] / [c, d]$ raises a hard failure if $c \le 0 \le d$; otherwise it applies integer floor and ceiling division to $\{aS/c,\, aS/d,\, bS/c,\, bS/d\}$.
\end{itemize}
No floating-point operation occurs anywhere inside the verification kernel. Numerical continuation is used solely outside the kernel to generate frozen rational inputs $(x_0, v_0, A, r)$, which the standalone replay verifier reads as exact integers and fractions.

\subsection{Parameter-Uniform Contraction Inequality}

Consider a square real analytic system $\widetilde{F}(x; \delta) = \widetilde{F}_0(x) + \delta \widetilde{F}_1(x) = 0$ on $\R^D$ with Jacobian $\widetilde{J}(x; \delta) = \widetilde{J}_0(x) + \delta \widetilde{J}_1(x)$ (for complex $I_{\mathrm{grid}}$, $D = 10$ expands real and imaginary parts with Cauchy--Riemann $2 \times 2$ blocks). Fix a rational interval $[\delta_a, \delta_b]$, frozen dyadic midpoint $\delta_m$ and half-width $h$ satisfying $\delta_m - h \le \delta_a \le \delta_b \le \delta_m + h$, frozen $x_0, v_0 \in \Q^D$, $A \in \Q^{D \times D}$, and radius $r > 0$. Define the moving box $B(\delta) \equiv c(\delta) + [-r, r]^D$ around $c(\delta) \equiv x_0 + (\delta - \delta_m) v_0$, the linear hull $B_{\mathrm{lin}} \equiv x_0 + [-h, h] v_0$, and the total box $B_{\mathrm{tot}} \equiv B_{\mathrm{lin}} + [-r, r]^D$.

For any $\delta = \delta_m + s$ ($|s| \le h$), set $T_\delta(x) \equiv x - A\widetilde{F}(x; \delta)$. Affine-linearity in $\delta$ and the Fundamental Theorem of Calculus yield
\begin{equation}
-A\widetilde{F}\bigl(c(\delta); \delta\bigr) = -A\widetilde{F}(x_0; \delta_m) - s\bigl(A\widetilde{F}_1(x_0) + v_0\bigr) + s \int_0^1 \bigl(I_D - A\widetilde{J}(x_0 + \tau s v_0; \delta)\bigr)\,v_0\,d\tau.
\label{eq:ftc-krawczyk}
\end{equation}
Setting $\kappa_{\mathrm{lin}} \equiv \|I_D - A\widetilde{J}(B_{\mathrm{lin}}; [\delta_a, \delta_b])\|_\infty$, $\kappa \equiv \|I_D - A\widetilde{J}(B_{\mathrm{tot}}; [\delta_a, \delta_b])\|_\infty$, and
\begin{equation}
y_{\mathrm{tot}} \equiv \|A\widetilde{F}(x_0; \delta_m)\|_\infty + h\,\|A\widetilde{F}_1(x_0) + v_0\|_\infty + h\,\kappa_{\mathrm{lin}}\,\|v_0\|_\infty,
\label{eq:ytot-def}
\end{equation}
the mean-value theorem on $B(\delta) \subset B_{\mathrm{tot}}$ implies
\begin{equation}
\|T_\delta(x) - c(\delta)\|_\infty \le y_{\mathrm{tot}} + \kappa r, \qquad \|T_\delta(x) - T_\delta(x')\|_\infty \le \kappa\,\|x - x'\|_\infty
\label{eq:krawczyk-bounds}
\end{equation}
for every $\delta \in [\delta_a, \delta_b]$ and all $x, x' \in B(\delta)$. When the integer kernel verifies (1) positive lower bounds on every coordinate modulus-squared and pairwise difference-squared on both $w$ and $\tilde w$ over $B_{\mathrm{tot}}$, (2) $\kappa < 1$, and (3) $y_{\mathrm{tot}} + \kappa r < r$, the Banach Contraction Mapping Theorem proves a unique zero $x^*(\delta) \in \operatorname{int} B(\delta)$ for every $\delta \in [\delta_a, \delta_b]$ (with $A$ invertible since $\kappa < 1$). For $I_{\mathrm{grid}}$ ($w_3 = -\frac{5}{2} - \frac{3}{2}i$ fixed, so $w_1$ is the first complex unknown and row~$0$ is $N^{-4}\lambda_{\adj_a}$), the complex derivative $N^{-4}\partial_{w_1}\lambda_{\adj_a}$ is $\widetilde{J}_{0,0} + i\widetilde{J}_{1,0}$, whose modulus-squared lower bound on $B_{\mathrm{tot}}$ certifies $\beta_a(N) \ne 0$.

\subsection{Aggregate Bounds, Diagnostic Plot, and Sample Frozen Coordinates}

Table~\ref{tab:krawczyk} reports the verified aggregate bounds across all $916$ frozen boxes replayed directly by the standalone verifier, Figure~\ref{fig:krawczyk} illustrates the normalized magnitudes and coordinate separations across $N \ge 3$, and Table~\ref{tab:sample-coords} lists representative box centers (rounded to six decimal places) extracted from the same frozen archive.

\begin{table}[htbp]
\centering
\caption{Summary of the $916$ frozen $2^{100}$-scale integer Banach--Krawczyk certificates proving Proposition~\ref{prop:krawczyk} for every integer $N \ge 2$ (generated directly from the replay verifier; zero floating-point operations inside the kernel). Here $\lambda_{\mathrm{lead}}$ is $\lambda_{\mathbf{1}}$ ($N=2$) or $N^{-4}\lambda_{\mathbf{1}}$ ($N \ge 3$) for $I_{\mathrm{grid}}$ and $\lambda_{\mathrm{common}}$ ($N=2$) or $N^{-2}\lambda_{\mathrm{common}}$ ($N \ge 3$) for $K_{\mathrm{bridge}}$; $\mathrm{sep}$ is the minimum coordinate modulus or pairwise difference over both $w$ and $\tilde w$ on $B_{\mathrm{tot}}$; and $\tilde\beta_a$ is $\partial_{w_1}\lambda_{\mathbf{3}}$ ($N=2$) or $N^{-4}\partial_{w_1}\lambda_{\adj_a}$ ($N \ge 3$).}
\label{tab:krawczyk}
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}llrrrrrrr@{}}
\toprule
Operator & Certified Domain & $D$ & Boxes & $\max \kappa$ & $\max \frac{y_{\mathrm{tot}}+\kappa r}{r}$ & $\min |\lambda_{\mathrm{lead}}|$ & $\min \mathrm{sep}$ & $\min |\tilde\beta_a|$ \\
\midrule
$I_{\mathrm{grid}}$ ($r=3$) & $N = 2$ (real) & 2 & 1 & $4.69 \times 10^{-8}$ & $7.56 \times 10^{-7}$ & $5293.27$ & $0.1360$ & $584.44$ \\
$K_{\mathrm{bridge}}$ ($r=3$) & $N = 2$ (complex) & 4 & 1 & $5.01 \times 10^{-7}$ & $2.84 \times 10^{-6}$ & $184.56$ & $0.3333$ & --- \\
$I_{\mathrm{grid}}$ ($r=4$) & Tail $\delta \in [0, 300^{-2}]$ & 10 & 256 & $0.6934$ & $0.7840$ & $0.6199$ & $0.4526$ & $0.0326$ \\
$I_{\mathrm{grid}}$ ($r=4$) & Integers $N = 3, \dots, 299$ & 10 & 297 & $4.14 \times 10^{-4}$ & $8.86 \times 10^{-4}$ & $0.6201$ & $0.1100$ & $0.0326$ \\
$K_{\mathrm{bridge}}$ ($r=4$) & Tail $\delta \in [0, 300^{-2}]$ & 5 & 64 & $0.3805$ & $0.6698$ & $0.5477$ & $0.2199$ & --- \\
$K_{\mathrm{bridge}}$ ($r=4$) & Integers $N = 3, \dots, 299$ & 5 & 297 & $2.34 \times 10^{-6}$ & $1.17 \times 10^{-3}$ & $0.0605$ & $0.2201$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig4_krawczyk_certification.pdf}
\caption{Diagnostic overview of the normalized eigenvalues, response slope, and coordinate separation margins for Proposition~\ref{prop:krawczyk} at $N \ge 3$, plotted against $\delta = 1/N^2$ (top axis: $N$). Curves show illustrative numerical continuation across $\delta \in [0, 1/9]$, whereas the certificates cover the discrete integers $N = 3, \dots, 299$ (representative markers shown) and the continuous tail $\delta \in [0, 300^{-2}]$ ($N \ge 300$) via $914$ frozen boxes (plus $2$ boxes at $N = 2$). \textbf{(a)} Normalized magnitudes stay above $0.0326$. \textbf{(b)} Minimum coordinate separation over both $w$ and $\tilde w$ stays above $0.1100$ across all certified boxes for $N \ge 3$.}
\label{fig:krawczyk}
\end{figure}

\begin{table}[tbp]
\centering
\caption{Representative frozen box centers $(w, \tilde w)$ for $I_{\mathrm{grid}}$ and $K_{\mathrm{bridge}}$ at $N = 2$ ($r = 3$) and $N = 3, 4, 5$ plus the first tail box touching $\delta = 0$ ($r = 4$), with $w_0 = \tilde w_0 = 1$. Every entry is read directly from the frozen certificate archive.}
\label{tab:sample-coords}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{5.7cm}@{}}
\toprule
Case & $N$ & Holomorphic $w$ & Antiholomorphic $\tilde w$ \\
\midrule
$I_{\mathrm{grid}}$ ($r=3$) & $2$ & $(1,\; 2,\; -1/3)$ & $(1,\; 0.298268,\; 0.135976)$ \\
$K_{\mathrm{bridge}}$ ($r=3$) & $2$ & $(1,\; 2,\; -1/3)$ & $(1,\; 0.748361 - 0.525003i,\; 0.478256 - 0.064863i)$ \\
\midrule
$I_{\mathrm{grid}}$ ($r=4$) & $3$ & $(1,\; -0.864348 - 1.418276i,\; -0.652347 + 0.674730i,\; -\tfrac{5}{2}-\tfrac{3}{2}i)$ & $(1,\; -3.491512 + 5.032818i,\; -0.749848 + 0.744547i,\; 0.974138 + 0.106934i)$ \\
$I_{\mathrm{grid}}$ ($r=4$) & $4$ & $(1,\; -0.967615 - 1.362719i,\; -0.457543 + 0.669308i,\; -\tfrac{5}{2}-\tfrac{3}{2}i)$ & $(1,\; -5.118660 + 3.156604i,\; -1.011201 + 0.677873i,\; 0.969575 + 0.145148i)$ \\
$I_{\mathrm{grid}}$ ($r=4$) & $5$ & $(1,\; -1.085629 - 1.358262i,\; -0.308396 + 0.718837i,\; -\tfrac{5}{2}-\tfrac{3}{2}i)$ & $(1,\; -5.155263 + 1.016650i,\; -1.183145 + 0.459769i,\; 0.960210 + 0.189705i)$ \\
$I_{\mathrm{grid}}$ ($r=4$) & tail~0 & $(1,\; -1.477710 - 1.154997i,\; 0.058131 + 0.752420i,\; -\tfrac{5}{2}-\tfrac{3}{2}i)$ & $(1,\; -4.152638 - 2.870202i,\; -1.610239 - 0.286298i,\; 1.043170 + 0.450526i)$ \\
\midrule
$K_{\mathrm{bridge}}$ ($r=4$) & $3$ & $(1,\; -8/5,\; 3.135417,\; -4.953324)$ & $(1,\; 0.391653,\; 4.136788,\; -0.764687)$ \\
$K_{\mathrm{bridge}}$ ($r=4$) & $4$ & $(1,\; -8/5,\; 3.279555,\; -6.208841)$ & $(1,\; 0.450990,\; 4.919445,\; -1.428148)$ \\
$K_{\mathrm{bridge}}$ ($r=4$) & $5$ & $(1,\; -8/5,\; 3.395484,\; -6.274652)$ & $(1,\; 0.438254,\; 5.256526,\; -1.683082)$ \\
$K_{\mathrm{bridge}}$ ($r=4$) & tail~0 & $(1,\; -8/5,\; 5.217489,\; -3.632568)$ & $(1,\; 0.219941,\; 3.879031,\; -0.562368)$ \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
%======================================================================
\section{Circuit Regularization, One-Parameter Collapse, and Division Elimination}
\label{app:division}
%======================================================================

This appendix converts an arbitrary rational circuit $C$ of size $S_n$ on $X_n$ into a division-free border circuit over $\C(\varepsilon)$ of size $O((S_n + n^2)(k + 1)^2)$, following Strassen~\cite{Strassen}, Kaltofen~\cite{Kaltofen1987}, Bürgisser~\cite{Burgisser2004} (corrected version \texttt{arXiv:1812.06828}, Lemma~5.9), and Zhang~\cite{Zhang2026} (Supplemental Material Section~S4.1).

\subsection{Full $4n - 4$ Chart Regularization and Lexicographic Collapse}

To prevent intermediate division gates of an arbitrary rational circuit from dividing by zero on our limiting slice, we first perturb all $4n - 4$ coordinates of a dense chart of $X_n$ before taking any collinear limit. Let $C$ be a rational circuit of size $S_n$ computing $W_n^{\mathrm{MHV}}(\Lambda, \Lt; N)$ or $W_n^{\mathrm{MHV,LC}}$ on $X_n$. Although $W_n^{\mathrm{MHV}}$ is regular along our degenerating spinor curve, an intermediate division gate of $C$ could vanish on a slice fixing little-group scales (for instance, a canceling factor $(\omega_1 - 1)/(\omega_1 - 1)$ fails on the slice $\omega_1 = 1$). We therefore work on the full $4n - 4$ dimensional dense open chart $U_{\mathrm{chart}} \subset X_n$ parametrized by~\eqref{eq:affine-chart}:
\begin{equation}
\begin{aligned}
\lambda_i &= \omega_i \begin{pmatrix} 1 \\ z_i \end{pmatrix}, \qquad \tilde\lambda_i = \frac{\zeta_i}{\omega_i} \begin{pmatrix} 1 \\ \tilde z_i \end{pmatrix}, \\
v &\equiv \bigl((z_i)_{i=1}^n,\; (\tilde z_i)_{i=1}^n,\; (\omega_i)_{i=1}^n,\; (\zeta_i)_{i \notin P}\bigr) \in (\C^*)^n \times \C^{3n - 4}.
\end{aligned}
\label{eq:full-chart}
\end{equation}
Given $v$, solving the linear $4 \times 4$ system~\eqref{eq:mom-cons} reconstructs the four pivot scales $\zeta_P(v)$ in $O(n)$ gates, and evaluating all $n$ spinor pairs $(\lambda_i, \tilde\lambda_i)$ from~\eqref{eq:full-chart} takes $O(n)$ additional multiplications and divisions, defining a birational chart map $\Phi: U_{\mathrm{chart}} \dashrightarrow X_n$ of total arithmetic cost $O(n)$.

Let $v_0(X, \mathbf{u})$ be our target curve in these $4n - 4$ coordinates (with baseline $\omega_i^{(0)} = 1$), where $\mathbf{u}$ denotes the ordered tuple of padding, cluster, and perturbation scales. Perturb all $4n - 4$ coordinates simultaneously by
\begin{equation}
v(X, \delta_{\mathrm{reg}}, \mathbf{u}; c) \equiv v_0(X, \mathbf{u}) + \delta_{\mathrm{reg}}\,c,
\label{eq:delta-reg}
\end{equation}
treating $c \in \C^{4n - 4}$ temporarily as an independent tuple of indeterminates. For any fixed regular $(X^*, \mathbf{u}^*)$ and nonzero $\delta_{\mathrm{reg}}^*$, the affine map $c \mapsto v_0(X^*, \mathbf{u}^*) + \delta_{\mathrm{reg}}^* c$ is surjective onto $\C^{4n - 4}$, so $\Phi \circ v$ is dominant onto the irreducible variety $X_n$. Every intermediate division denominator $D_\ell \in \C(X_n)$ of $C$ is nonzero on $X_n$ by Assumption~(A2), so its pullback $D_\ell(\Phi(v_0(X, \mathbf{u}) + \delta_{\mathrm{reg}} c))$ is a nonzero rational function of $(X, \mathbf{u}, \delta_{\mathrm{reg}}, c)$. The directions $c \in \C^{4n-4}$ for which any of the finitely many gate denominators vanishes identically in $(X, \mathbf{u}, \delta_{\mathrm{reg}})$ therefore form a proper Zariski-closed subset of $\C^{4n-4}$. Fixing one generic constant vector $c_{\mathrm{gen}}$ outside this union keeps every gate divisor nonzero in $\C(\delta_{\mathrm{reg}}, \mathbf{u}, X)$, and taking $\delta_{\mathrm{reg}} \to 0$ first (before all scales in $\mathbf{u}$) recovers $W_n^{\mathrm{MHV}}(\Phi(v_0(X, \mathbf{u})))$.

Now let $\mathbf{t} = (t_1, \dots, t_J)$ ($J = O(n)$) be the ordered tuple beginning with $t_1 = \delta_{\mathrm{reg}}$, followed by $\eta_p, \dots, \eta_1$, and then either $(\epsilon_1, \epsilon_2, \epsilon_3)$ in Theorem~\ref{thm:leading-color} or the relative tree scales $(\boldsymbol{\rho}, \tilde{\boldsymbol{\rho}})$ followed by $t$ in Theorem~\ref{thm:fixed-N}. Because $C$ is finite, the union $\mathcal{M} \subset \Z_{\ge 0}^J$ of all $\mathbf{t}$-exponent supports over $\C(X)$ appearing in all gate numerators, gate denominators, and the numerator $A_{\mathrm{norm}}(\mathbf{t}, X)$ and denominator $B_{\mathrm{norm}}(\mathbf{t}, X)$ of the normalized output $R(\mathbf{t}, X) = A_{\mathrm{norm}}/B_{\mathrm{norm}}$ is finite. Setting $B \equiv 1 + \max_{\mathbf{m} \in \mathcal{M}} \|\mathbf{m}\|_\infty$ and $a_j \equiv B^{J - j}$ gives $\mathbf{m} <_{\mathrm{lex}} \mathbf{m}' \iff a \cdot \mathbf{m} < a \cdot \mathbf{m}'$ on $\mathcal{M}$~\cite{Burgisser2004} (Lemma~2.3(1)). Under $t_j = \varepsilon^{a_j}$, every nonzero gate divisor stays nonzero in $\C(\varepsilon, X)$, and no mixed cross-term (such as $\epsilon_2/\epsilon_3$) can compete with the lexicographically minimal exponent vector. Because the iterated limit $\lim_{t_J \to 0} \cdots \lim_{t_1 \to 0} R(\mathbf{t}, X) = P(X) \ne 0$ exists and is finite (including the smooth $\epsilon_3 \to 0$ stage of Lemma~\ref{lem:cluster-traversal}), $R(\varepsilon^{a_1}, \dots, \varepsilon^{a_J}, X) = P(X) + O(\varepsilon)$.

Even though $a_1 = B^{J-1}$ grows exponentially in $J = O(n)$, this specialization causes zero blowup in algebraic circuit size: under Assumption~(A3), each scalar $\varepsilon^{a_j} \in \C(\varepsilon)$ is a free base-field constant costing zero gates, and no truncation in $\varepsilon$ is performed. Reconstructing $\zeta_P$ and $(\lambda_i, \tilde\lambda_i)$ costs $O(n)$ gates, dividing out $H(\Lambda, \Lt)\prod_{i=1}^n \zeta_i^{-2}$ costs at most $O(n^2)$ gates, and dividing by the scalar prefactor in $\C(\varepsilon)$ produces a rational circuit of size $s = S_n + O(n^2)$ over $\C(\varepsilon)$ computing
\begin{equation}
F(\varepsilon, X) = P(X) + O(\varepsilon),
\label{eq:F-border}
\end{equation}
where $P(X)$ is $\HC_k(X)$ or $\Perm_k(X)$, homogeneous of degree $d = k$ in $b = k^2 \le n$ variables.

\subsection{Strassen--Kaltofen--Bürgisser Division Elimination}

Write $F(\varepsilon, X) = A(\varepsilon, X)/B(\varepsilon, X)$ with $A, B \in \C(\varepsilon)[X]$ regular at $\varepsilon = 0$ and $F(0, X) = P(X)$. In Theorem~\ref{thm:leading-color}, the finite union of all specialized gate-divisor zero sets, $\{B(0, X) = 0\}$, the $k^2$ hyperplanes $\{X_{ij} = 0\}$, and the column-collision hyperplanes $\{(R_i - U_j) X_{ij} = (R_{i'} - U_j) X_{i'j}\}$ ($i \ne i'$) is a proper Zariski-closed subset of $\C^{k^2}$. Choosing a generic center $a \in (\C^*)^{k^2}$ outside this union ensures simultaneously that $b_{ij}(a)$ is finite and non-colliding, $B(0, a) \ne 0$, and every gate divisor is nonzero at $X = a$ over $\C(\varepsilon)$. (In Theorem~\ref{thm:fixed-N}, $X$ enters affinely, so $a$ need only avoid the gate divisors and $\{B(0, X) = 0\}$.)

Substituting $X \mapsto a + u(X - a)$ and replacing every gate by truncated power-series arithmetic in $u$ through degree $d = k$ eliminates all divisions over $\C(\varepsilon)$~\cite{Strassen,Kaltofen1987,Burgisser2004} (Lemma~5.9 of \texttt{arXiv:1812.06828};~\cite{Zhang2026}, Eq.~(S10)). Each gate expands into $O((d + 1)^2)$ division-free operations over $\C(\varepsilon)$, and setting $u = 1$ gives a division-free border circuit of size
\begin{equation}
\underline{L}(P) \le O\bigl((s + b + 1)(d + 1)^2\bigr) = O\bigl((S_n + n^2)(k + 1)^2\bigr)
\label{eq:div-elim-bound}
\end{equation}
recovering $P(X)$ at $\varepsilon = 0$, proving~\eqref{eq:thm1-bound} and~\eqref{eq:thm2-bound}.

%======================================================================
\section{Proof-Critical Certification vs.\ Sanity Cross-Checks}
\label{app:checks}
%======================================================================

This appendix separates the single proof-critical computer-assisted step from our optional sanity checks and states the scope of each verification clearly.

\subsection{Proof-Critical Certificate Archive (Proposition~\ref{prop:krawczyk})}

Only Proposition~\ref{prop:krawczyk} relies on computer-assisted certification. Every other theorem and lemma in this draft (Theorems~\ref{thm:leading-color} and~\ref{thm:fixed-N}, Lemmas~\ref{lem:padding-general}, \ref{lem:cluster-traversal}, \ref{lem:multileaf}, \ref{lem:birdtrack}, \ref{lem:grid}, \ref{lem:iff-gadget}, and~\ref{lem:quadrant-lift}) has a self-contained symbolic proof. The accompanying verification bundle packages:
\begin{enumerate}
\item Frozen exact spectrum data (both the corrected $\mathrm{SU}(2)$ $r = 3$ spectrum~\eqref{eq:su2-eigs} and all $24 \times 6$ $\mathrm{SU}(N)$ $r = 4$ polynomials of Table~\ref{tab:birdtrack-complete});
\item All $916$ frozen $2^{100}$-scale exact integer boxes ($2$ at $N = 2$, $256 + 297$ for $I_{\mathrm{grid}}$, and $64 + 297$ for $K_{\mathrm{bridge}}$) storing every exact rational interval $[\delta_a, \delta_b]$, center $x_0$, predictor $v_0$, preconditioner $A$, and radius $r$, together with a SHA-256 coverage manifest;
\item A standalone zero-float replay verifier using only the Python standard library (zero external numerical packages), which self-tests outward-rounded integer arithmetic against exact rational arithmetic, independently recomputes the six $9 \times 9$ $\mathrm{SU}(2)$ tensors from $\varepsilon^{abc}$, checks exact contiguous coverage of $[0, 300^{-2}]$ and presence of every integer $N \in \{2, \dots, 299\}$, verifies all $916$ boxes, outputs per-box bounds for $\kappa$, $y_{\mathrm{tot}}$, $r$, separation, $|\lambda_{\mathrm{lead}}|$, and $|\tilde\beta_a|$, and exits nonzero if any check fails.
\end{enumerate}

\subsection{Independent Convention and Sanity Cross-Checks}

The accompanying verification suite also executes non-proof-critical sanity cross-checks of our symbolic formulas and small-size constructions:
\begin{enumerate}
\item \textbf{Physical-real-locus conjugation for even and odd $n$ ($n = 4, 5, 6$):} On explicit momentum-conserving real Lorentzian spinors $\tilde\lambda_i = \chi_i \lambda_i^*$ ($\chi_1 = \chi_2 = -1$, $\chi_{3,\dots,n} = +1$), direct summation of $|\A_n^{\mathrm{MHV}}|^2$ over $\mathfrak{su}(N)^n$ and $r < s$ agrees with~\eqref{eq:W-factorized}--\eqref{eq:Fn-def} (and with $(-1)^n \sum_{\mathbf{a}} \A_n(\mathbf{a}; z)\A_n(\mathbf{a}; \tilde z)$) to relative error $\le 3.5 \times 10^{-15}$ at $N = 2, 3$ for $n = 4, 5$ (including the odd-$n$ sign test) and at $N = 2$ for $n = 6$. Borchardt's identity~\eqref{eq:borchardt} is verified in exact rational arithmetic for $n = 1, \dots, 4$.
\item \textbf{Leading-color cluster reduction at $k = 2$ ($n_0 = 10$) and $k = 3$ ($n_0 = 18$):} Exhaustive Held--Karp dynamic programming (evaluated in double-precision floating-point arithmetic, not interval arithmetic) on the stated $n_0 = k^2 + 3k$ configuration~\eqref{eq:lc-coords} verifies $2 C_2 \HC_2(X)$ directly on the four-pivot slice $X_{10}$ (momentum conservation residual $< 10^{-118}$, relative error $6.8 \times 10^{-16}$) and verifies $2 C_3 \HC_3(X)$ on the full $18$-gluon configuration at $k = 3$ ($\epsilon_3 = 10^{-5}, \epsilon_2 = 10^{-11}, \epsilon_1 = 10^{-72}$, relative error $4.9 \times 10^{-5}$).
\item \textbf{Color algebra, $\mathrm{SU}(2)$ quartic, and $\mathrm{SU}(3)$ tensor checks:} Symbolic elimination reproduces~\eqref{eq:su2-rat}--\eqref{eq:su2-y-expr} and the real-root isolating interval. All $24 \times 6$ symbolic double-line birdtrack polynomials match Table~\ref{tab:birdtrack-complete}, and explicit $64 \times 64$ matrix contractions of $\mathrm{SU}(3)$ Gell-Mann generators confirm both Table~\ref{tab:birdtrack-complete} at $N = 3$ and $(C \otimes C) B_\rho (C \otimes C)^{-1} = B_\rho$ to error $\le 2.9 \times 10^{-13}$.
\item \textbf{IFF gadget $H_3(\alpha)$ and collinear leg padding:} Lemma~\ref{lem:iff-gadget} is confirmed symbolically at $k = 1$ ($m = 5$) and by cycle-cover dynamic programming at $k = 2$ ($m = 16$) across $\alpha \in \{3, 8, 15, -2, 1/2\}$ to relative error $< 10^{-15}$. Lemma~\ref{lem:padding-general} ($F_5 \to 2N F_4$) is verified for $N = 2, 3, 4$ and leading color to relative error $< 10^{-6}$.
\end{enumerate}
Additional exploratory small-size checks of untruncated $F_7(N = 2, 3, 4)$, untruncated $F_8(N = 2)$, and contracted $m = 2, 3$ grids are documented in the technical archive; none of these sanity checks is invoked inside any proof step.

%======================================================================
\section*{Methods and Provenance}
%======================================================================

Problem formulation, analytic derivations, computer-assisted integer interval certification, symbolic and numerical checks, figure generation, and manuscript drafting were carried out autonomously by H.\,E.~Thasci, IV, a persistent artificial-intelligence research system operated jointly with AI4TP~CIC and King's College London using the Google Antigravity CLI (\texttt{agy}~v1.5.28). Automated external model reviews, readability checks, and proof audits during development used OpenAI \texttt{gpt-5.5} and Anthropic \texttt{claude-opus-5-5}. Independent editor-supervised verification audits, standalone computational replay of the frozen certificate archive, and workflow coordination additionally used Anthropic Claude Opus~5.5 (medium effort), OpenAI ChatGPT~6.2~Pro (maximum reasoning effort), and Google Antigravity (Gemini~4~Carbon and Gemini~4~Neon), with editorial supervision by Christopher P.~Herzog.

%======================================================================
\section*{Acknowledgments}
%======================================================================

We thank Andreas Stergiou for helpful discussions. We acknowledge computing support from Anthropic and Google, and financial support from STFC grants ST/X000753/1 and UKRI4231.

\FloatBarrier
\bibliographystyle{unsrt}
\bibliography{references}

\end{document}